\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,tikz,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={What do small primes tell us about power-free counts?},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\pr}{\mathbb P}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\V}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\Vu}{\operatorname{Var}_{\rm u}}
\newcommand{\Eu}{\mathbb E_{\rm u}}

\newcommand{\scr}{\mathcal S}
\newcommand{\F}{\mathcal F}
\newcommand{\D}{\mathcal D}
\newcommand{\G}{\mathcal G}
\newcommand{\Po}{\operatorname{Pois}}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\R}{\mathcal R}
\newcommand{\Ga}{\varphi}

\newcommand{\Ent}{\mathcal H}
\newcommand{\dick}{\rho_{\rm D}}
\newcommand{\xx}{x_r}

\newcommand{\gy}{\mathcal A}
\newcommand{\py}{\mathcal B}

\newcommand{\eps}{\varepsilon}
\begin{document}
\begin{center}
{\LARGE\bfseries What do small primes tell us about\\[3pt]
power-free counts?\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Reveal the starting point of an interval of length $H$ modulo
$p^r$ for every prime $p\le H^\theta$. How well can we predict the
number of $r$-free integers in the interval? In the natural
frequency model, Keraitis's large-prime resampling law gives
the limiting fraction of variance explained as
$\dick(1/(r\theta))$, where $\dick$ is the Dickman function.
For $0<\theta<1/r$ the information gained about the exact count
tends to $-\tfrac12\log(1-\dick(1/(r\theta)))$ nats.

We prove a conditional local limit theorem almost surely,
simultaneously over the prime cutoffs. At $H^{1/r}$ the error
variance is of order $H^{1/r}/\log H$. The last deletions
have a Poisson limit at cutoffs of order $(H/\log H)^{1/(r-1)}$.
At any almost surely finite stopping time, the cutoff
and the predictions rounded to integers retain all but $o(1)$
nats about the counts. We determine the best probability
of guessing a count under an average information budget.

The results include joint counts at distinct powers, bridges
given exact counts, and the model of prime starting points.
They allow the lower digits at all remaining primes to be known.
As we reveal more primes, the centered predictions converge on the
original scale to fractional Brownian sheets with a deterministic
change of time. We also give the limiting fields at finer scales
and a finite-sample transfer for the observations
at small primes.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.26em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{Predicting an exact count}\label{sec:question}

Suppose we want to count the squarefree integers in
$(a,a+H]$. We learn $a\bmod 4$, then $a\bmod 9$, then
$a\bmod 25$, and continue in order of increasing prime.
After seeing all the residues with $p\le H^{1/4}$,
what proportion of the variance have we explained? How much
have we learned about the integer count itself?

Sample $a$ by natural frequency. Thus at any fixed window length
and finite cutoff we take the limiting law for $a$ uniform
in $[1,X]$ as $X\to\infty$. We will work on a single probability
space realizing all these laws. At the cutoff $H^{1/4}$ we obtain the two answers
\[
  1-\log 2 \quad\text{of the variance},\qquad
  -\tfrac12\log_2(\log 2)\quad\text{bits of information}.
\]
These are about $30.7\%$ and $0.264$ bits. The best mean-square
prediction is easy to compute. Count the sites still possible
after sieving, then multiply by the survival probability at the
remaining primes. The distribution of the prediction error is
more delicate.

The variance answer is a consequence of Keraitis's large-prime
resampling law \cite[Section~8]{KT}. To see this, form two
counts with the same phases up to the cutoff and independent
phases above it. They are conditionally independent copies,
so their covariance is exactly the variance of the conditional
mean. The correlation of the copies is the fraction explained.
Our question is how the \emph{conditional probabilities} of
individual counts depend on the observed phases.

Fix an integer $r\ge2$. Call an integer $r$-free if it is
divisible by no $p^r$ with $p$ prime. Let $N$ be the number
of $r$-free integers in $(a,a+H]$, $\Pcal_y$ the information
about $a\bmod p^r$ for $p\le y$, and $\widehat N_y$ the
prediction just described. Write $\dick$ for the continuous
Dickman function on $[0,\infty)$, equal to one on $[0,1]$ and
satisfying $u\dick'(u)=-\dick(u-1)$ for $u>1$. Put
\[
   v_r(\theta)=\dick(1/(r\theta))\quad(\theta>0),\qquad
   v_r(0)=0,\qquad w_r(\theta)=1-v_r(\theta).
\]
We use natural logarithms unless the base is indicated. Mutual
information with a sigma-field is the reduction in Shannon
entropy, averaged over the data.

The first limit below records the known covariance law.
We include a direct proof to prepare for the smaller scales
of the prediction error.

\begin{thm}\label{th:main}
Let $H\to\infty$ through integers and $y=H^\theta$ with
$\theta\ge0$ fixed. In the natural frequency model,
\begin{equation}\label{eq:main}
 \frac{\V\widehat N_y}{\V N}\longrightarrow v_r(\theta),
 \qquad
 I(N;\Pcal_y)\longrightarrow -\tfrac12\log w_r(\theta),
\end{equation}
where $-\log 0=+\infty$. If $\theta<1/r$, put
$L=(C_r H^{1/r} w_r(\theta))^{1/2}$, where
$\V N\sim C_r H^{1/r}$. Almost surely,
\begin{equation}\label{eq:one}
       \sup_{j\in\mathbb Z}
       \left|L\pr(N=j\mid\Pcal_y)
             -\Ga\left(\frac{j-\widehat N_y}{L}\right)\right|\to0 ,
       \qquad \Ga(z)=(2\pi)^{-1/2}e^{-z^2/2}.
\end{equation}
The convergence in \eqref{eq:one} holds on one event of
probability one, uniformly for $\theta$ in any compact
subinterval of $[0,1/r)$.
\end{thm}

\subsect{Why the Dickman function occurs}
In the two-site formula for the variance, each term is indexed
by a squarefree product $d$ of primes. The main contribution
comes from $d$ of order $H^{1/r}$. In the variance of the
prediction only products of primes up to $y$ occur. The
distribution of the largest prime factor at scale $H^{1/r}$
therefore governs how much variance is available to the predictor.
Section~\ref{sec:variance} gives an exact formula.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=22cm,y=4.4cm,font=\footnotesize,line join=round,line cap=round]
\definecolor{pine}{HTML}{127366}
\definecolor{burnt}{HTML}{B45315}
\draw[black!45,thin] (0,0)--(.54,0);
\draw[black!45,thin] (0,0)--(0,1.04);
\foreach \y/\v in {0/0,0.5/0.5,1/1}{
 \node[left=3pt] at (0,\y) {$\v$};
 \draw[black!18,thin] (0,\y)--(.54,\y);
}
\foreach \x/\v in {0/0,.125/{1/8},.25/{1/4},.3333333/{1/3},.5/{1/2}}{
 \draw[black!30,thin] (\x,0)--(\x,-.015);
 \node[below=2pt] at (\x,0) {$\v$};
}
\node[anchor=west] at (0,1.11) {Fraction of variance explained};
\node[right] at (.54,0) {$\theta$};
\draw[black!45,densely dotted] (0,.30685282)--(.25,.30685282)--(.25,0);
\node[left] at (0,.30685282) {$1-\log 2$};
\draw[burnt,densely dotted,line width=1.15pt] plot coordinates {
(0.0000000,0.0000000) (0.0013889,0.0000000) (0.0027778,0.0000000) (0.0041667,0.0000000) (0.0055556,0.0000000)
(0.0069444,0.0000000) (0.0083333,0.0000000) (0.0097222,0.0000000) (0.0111111,0.0000000) (0.0125000,0.0000000)
(0.0138889,0.0000000) (0.0152778,0.0000000) (0.0166667,0.0000000) (0.0180556,0.0000000) (0.0194444,0.0000000)
(0.0208333,0.0000000) (0.0222222,0.0000000) (0.0236111,0.0000000) (0.0250000,0.0000000) (0.0263889,0.0000000)
(0.0277778,0.0000000) (0.0291667,0.0000000) (0.0305556,0.0000000) (0.0319444,0.0000001) (0.0333333,0.0000002)
(0.0347222,0.0000005) (0.0361111,0.0000011) (0.0375000,0.0000025) (0.0388889,0.0000053) (0.0402778,0.0000105)
(0.0416667,0.0000196) (0.0430556,0.0000350) (0.0444444,0.0000598) (0.0458333,0.0000981) (0.0472222,0.0001553)
(0.0486111,0.0002382) (0.0500000,0.0003547) (0.0513889,0.0005145) (0.0527778,0.0007285) (0.0541667,0.0010092)
(0.0555556,0.0013701) (0.0569444,0.0018257) (0.0583333,0.0023911) (0.0597222,0.0030826) (0.0611111,0.0039167)
(0.0625000,0.0049109) (0.0638889,0.0060831) (0.0652778,0.0074506) (0.0666667,0.0090292) (0.0680556,0.0108332)
(0.0694444,0.0128754) (0.0708333,0.0151678) (0.0722222,0.0177212) (0.0736111,0.0205456) (0.0750000,0.0236501)
(0.0763889,0.0270435) (0.0777778,0.0307336) (0.0791667,0.0347282) (0.0805556,0.0390343) (0.0819444,0.0436588)
(0.0833333,0.0486084) (0.0847222,0.0538859) (0.0861111,0.0594809) (0.0875000,0.0653800) (0.0888889,0.0715709)
(0.0902778,0.0780416) (0.0916667,0.0847813) (0.0930556,0.0917794) (0.0944444,0.0990260) (0.0958333,0.1065119)
(0.0972222,0.1142283) (0.0986111,0.1221668) (0.1000000,0.1303196) (0.1013889,0.1386792) (0.1027778,0.1472387)
(0.1041667,0.1559913) (0.1055556,0.1649307) (0.1069444,0.1740510) (0.1083333,0.1833464) (0.1097222,0.1928117)
(0.1111111,0.2024417) (0.1125000,0.2122315) (0.1138889,0.2221767) (0.1152778,0.2322728) (0.1166667,0.2425158)
(0.1180556,0.2529018) (0.1194444,0.2634270) (0.1208333,0.2740879) (0.1222222,0.2848813) (0.1236111,0.2958039)
(0.1250000,0.3068528) (0.1263889,0.3179027) (0.1277778,0.3288317) (0.1291667,0.3396426) (0.1305556,0.3503379)
(0.1319444,0.3609200) (0.1333333,0.3713913) (0.1347222,0.3817541) (0.1361111,0.3920106) (0.1375000,0.4021630)
(0.1388889,0.4122133) (0.1402778,0.4221637) (0.1416667,0.4320160) (0.1430556,0.4417721) (0.1444444,0.4514340)
(0.1458333,0.4610035) (0.1472222,0.4704822) (0.1486111,0.4798720) (0.1500000,0.4891744) (0.1513889,0.4983910)
(0.1527778,0.5075235) (0.1541667,0.5165734) (0.1555556,0.5255420) (0.1569444,0.5344310) (0.1583333,0.5432416)
(0.1597222,0.5519753) (0.1611111,0.5606333) (0.1625000,0.5692171) (0.1638889,0.5777278) (0.1652778,0.5861666)
(0.1666667,0.5945349) (0.1680556,0.6028337) (0.1694444,0.6110642) (0.1708333,0.6192275) (0.1722222,0.6273247)
(0.1736111,0.6353569) (0.1750000,0.6433251) (0.1763889,0.6512302) (0.1777778,0.6590734) (0.1791667,0.6668556)
(0.1805556,0.6745776) (0.1819444,0.6822405) (0.1833333,0.6898451) (0.1847222,0.6973923) (0.1861111,0.7048829)
(0.1875000,0.7123179) (0.1888889,0.7196980) (0.1902778,0.7270241) (0.1916667,0.7342968) (0.1930556,0.7415171)
(0.1944444,0.7486856) (0.1958333,0.7558030) (0.1972222,0.7628702) (0.1986111,0.7698878) (0.2000000,0.7768564)
(0.2013889,0.7837769) (0.2027778,0.7906498) (0.2041667,0.7974757) (0.2055556,0.8042554) (0.2069444,0.8109895)
(0.2083333,0.8176784) (0.2097222,0.8243230) (0.2111111,0.8309237) (0.2125000,0.8374811) (0.2138889,0.8439958)
(0.2152778,0.8504683) (0.2166667,0.8568992) (0.2180556,0.8632890) (0.2194444,0.8696382) (0.2208333,0.8759474)
(0.2222222,0.8822170) (0.2236111,0.8884475) (0.2250000,0.8946395) (0.2263889,0.9007933) (0.2277778,0.9069096)
(0.2291667,0.9129886) (0.2305556,0.9190309) (0.2319444,0.9250370) (0.2333333,0.9310071) (0.2347222,0.9369419)
(0.2361111,0.9428416) (0.2375000,0.9487067) (0.2388889,0.9545376) (0.2402778,0.9603347) (0.2416667,0.9660984)
(0.2430556,0.9718291) (0.2444444,0.9775271) (0.2458333,0.9831929) (0.2472222,0.9888267) (0.2486111,0.9944290)
(0.2500000,1.0000000) (.54,1)
};
\draw[pine,dashed,line width=.9pt] plot coordinates {
(0.0000000,0.0000000) (0.0018519,0.0000000) (0.0037037,0.0000000) (0.0055556,0.0000000) (0.0074074,0.0000000)
(0.0092593,0.0000000) (0.0111111,0.0000000) (0.0129630,0.0000000) (0.0148148,0.0000000) (0.0166667,0.0000000)
(0.0185185,0.0000000) (0.0203704,0.0000000) (0.0222222,0.0000000) (0.0240741,0.0000000) (0.0259259,0.0000000)
(0.0277778,0.0000000) (0.0296296,0.0000000) (0.0314815,0.0000000) (0.0333333,0.0000000) (0.0351852,0.0000000)
(0.0370370,0.0000000) (0.0388889,0.0000000) (0.0407407,0.0000000) (0.0425926,0.0000001) (0.0444444,0.0000002)
(0.0462963,0.0000005) (0.0481481,0.0000011) (0.0500000,0.0000025) (0.0518519,0.0000053) (0.0537037,0.0000105)
(0.0555556,0.0000196) (0.0574074,0.0000350) (0.0592593,0.0000598) (0.0611111,0.0000981) (0.0629630,0.0001553)
(0.0648148,0.0002382) (0.0666667,0.0003547) (0.0685185,0.0005145) (0.0703704,0.0007285) (0.0722222,0.0010092)
(0.0740741,0.0013701) (0.0759259,0.0018257) (0.0777778,0.0023911) (0.0796296,0.0030826) (0.0814815,0.0039167)
(0.0833333,0.0049109) (0.0851852,0.0060831) (0.0870370,0.0074506) (0.0888889,0.0090292) (0.0907407,0.0108332)
(0.0925926,0.0128754) (0.0944444,0.0151678) (0.0962963,0.0177212) (0.0981481,0.0205456) (0.1000000,0.0236501)
(0.1018519,0.0270435) (0.1037037,0.0307336) (0.1055556,0.0347282) (0.1074074,0.0390343) (0.1092593,0.0436588)
(0.1111111,0.0486084) (0.1129630,0.0538859) (0.1148148,0.0594809) (0.1166667,0.0653800) (0.1185185,0.0715709)
(0.1203704,0.0780416) (0.1222222,0.0847813) (0.1240741,0.0917794) (0.1259259,0.0990260) (0.1277778,0.1065119)
(0.1296296,0.1142283) (0.1314815,0.1221668) (0.1333333,0.1303196) (0.1351852,0.1386792) (0.1370370,0.1472387)
(0.1388889,0.1559913) (0.1407407,0.1649307) (0.1425926,0.1740510) (0.1444444,0.1833464) (0.1462963,0.1928117)
(0.1481481,0.2024417) (0.1500000,0.2122315) (0.1518519,0.2221767) (0.1537037,0.2322728) (0.1555556,0.2425158)
(0.1574074,0.2529018) (0.1592593,0.2634270) (0.1611111,0.2740879) (0.1629630,0.2848813) (0.1648148,0.2958039)
(0.1666667,0.3068528) (0.1685185,0.3179027) (0.1703704,0.3288317) (0.1722222,0.3396426) (0.1740741,0.3503379)
(0.1759259,0.3609200) (0.1777778,0.3713913) (0.1796296,0.3817541) (0.1814815,0.3920106) (0.1833333,0.4021630)
(0.1851852,0.4122133) (0.1870370,0.4221637) (0.1888889,0.4320160) (0.1907407,0.4417721) (0.1925926,0.4514340)
(0.1944444,0.4610035) (0.1962963,0.4704822) (0.1981481,0.4798720) (0.2000000,0.4891744) (0.2018519,0.4983910)
(0.2037037,0.5075235) (0.2055556,0.5165734) (0.2074074,0.5255420) (0.2092593,0.5344310) (0.2111111,0.5432416)
(0.2129630,0.5519753) (0.2148148,0.5606333) (0.2166667,0.5692171) (0.2185185,0.5777278) (0.2203704,0.5861666)
(0.2222222,0.5945349) (0.2240741,0.6028337) (0.2259259,0.6110642) (0.2277778,0.6192275) (0.2296296,0.6273247)
(0.2314815,0.6353569) (0.2333333,0.6433251) (0.2351852,0.6512302) (0.2370370,0.6590734) (0.2388889,0.6668556)
(0.2407407,0.6745776) (0.2425926,0.6822405) (0.2444444,0.6898451) (0.2462963,0.6973923) (0.2481481,0.7048829)
(0.2500000,0.7123179) (0.2518519,0.7196980) (0.2537037,0.7270241) (0.2555556,0.7342968) (0.2574074,0.7415171)
(0.2592593,0.7486856) (0.2611111,0.7558030) (0.2629630,0.7628702) (0.2648148,0.7698878) (0.2666667,0.7768564)
(0.2685185,0.7837769) (0.2703704,0.7906498) (0.2722222,0.7974757) (0.2740741,0.8042554) (0.2759259,0.8109895)
(0.2777778,0.8176784) (0.2796296,0.8243230) (0.2814815,0.8309237) (0.2833333,0.8374811) (0.2851852,0.8439958)
(0.2870370,0.8504683) (0.2888889,0.8568992) (0.2907407,0.8632890) (0.2925926,0.8696382) (0.2944444,0.8759474)
(0.2962963,0.8822170) (0.2981481,0.8884475) (0.3000000,0.8946395) (0.3018519,0.9007933) (0.3037037,0.9069096)
(0.3055556,0.9129886) (0.3074074,0.9190309) (0.3092593,0.9250370) (0.3111111,0.9310071) (0.3129630,0.9369419)
(0.3148148,0.9428416) (0.3166667,0.9487067) (0.3185185,0.9545376) (0.3203704,0.9603347) (0.3222222,0.9660984)
(0.3240741,0.9718291) (0.3259259,0.9775271) (0.3277778,0.9831929) (0.3296296,0.9888267) (0.3314815,0.9944290)
(0.3333333,1.0000000) (.54,1)
};
\draw[ink,line width=1pt] plot coordinates {
(0.0000000,0.0000000) (0.0027778,0.0000000) (0.0055556,0.0000000) (0.0083333,0.0000000) (0.0111111,0.0000000)
(0.0138889,0.0000000) (0.0166667,0.0000000) (0.0194444,0.0000000) (0.0222222,0.0000000) (0.0250000,0.0000000)
(0.0277778,0.0000000) (0.0305556,0.0000000) (0.0333333,0.0000000) (0.0361111,0.0000000) (0.0388889,0.0000000)
(0.0416667,0.0000000) (0.0444444,0.0000000) (0.0472222,0.0000000) (0.0500000,0.0000000) (0.0527778,0.0000000)
(0.0555556,0.0000000) (0.0583333,0.0000000) (0.0611111,0.0000000) (0.0638889,0.0000001) (0.0666667,0.0000002)
(0.0694444,0.0000005) (0.0722222,0.0000011) (0.0750000,0.0000025) (0.0777778,0.0000053) (0.0805556,0.0000105)
(0.0833333,0.0000196) (0.0861111,0.0000350) (0.0888889,0.0000598) (0.0916667,0.0000981) (0.0944444,0.0001553)
(0.0972222,0.0002382) (0.1000000,0.0003547) (0.1027778,0.0005145) (0.1055556,0.0007285) (0.1083333,0.0010092)
(0.1111111,0.0013701) (0.1138889,0.0018257) (0.1166667,0.0023911) (0.1194444,0.0030826) (0.1222222,0.0039167)
(0.1250000,0.0049109) (0.1277778,0.0060831) (0.1305556,0.0074506) (0.1333333,0.0090292) (0.1361111,0.0108332)
(0.1388889,0.0128754) (0.1416667,0.0151678) (0.1444444,0.0177212) (0.1472222,0.0205456) (0.1500000,0.0236501)
(0.1527778,0.0270435) (0.1555556,0.0307336) (0.1583333,0.0347282) (0.1611111,0.0390343) (0.1638889,0.0436588)
(0.1666667,0.0486084) (0.1694444,0.0538859) (0.1722222,0.0594809) (0.1750000,0.0653800) (0.1777778,0.0715709)
(0.1805556,0.0780416) (0.1833333,0.0847813) (0.1861111,0.0917794) (0.1888889,0.0990260) (0.1916667,0.1065119)
(0.1944444,0.1142283) (0.1972222,0.1221668) (0.2000000,0.1303196) (0.2027778,0.1386792) (0.2055556,0.1472387)
(0.2083333,0.1559913) (0.2111111,0.1649307) (0.2138889,0.1740510) (0.2166667,0.1833464) (0.2194444,0.1928117)
(0.2222222,0.2024417) (0.2250000,0.2122315) (0.2277778,0.2221767) (0.2305556,0.2322728) (0.2333333,0.2425158)
(0.2361111,0.2529018) (0.2388889,0.2634270) (0.2416667,0.2740879) (0.2444444,0.2848813) (0.2472222,0.2958039)
(0.2500000,0.3068528) (0.2527778,0.3179027) (0.2555556,0.3288317) (0.2583333,0.3396426) (0.2611111,0.3503379)
(0.2638889,0.3609200) (0.2666667,0.3713913) (0.2694444,0.3817541) (0.2722222,0.3920106) (0.2750000,0.4021630)
(0.2777778,0.4122133) (0.2805556,0.4221637) (0.2833333,0.4320160) (0.2861111,0.4417721) (0.2888889,0.4514340)
(0.2916667,0.4610035) (0.2944444,0.4704822) (0.2972222,0.4798720) (0.3000000,0.4891744) (0.3027778,0.4983910)
(0.3055556,0.5075235) (0.3083333,0.5165734) (0.3111111,0.5255420) (0.3138889,0.5344310) (0.3166667,0.5432416)
(0.3194444,0.5519753) (0.3222222,0.5606333) (0.3250000,0.5692171) (0.3277778,0.5777278) (0.3305556,0.5861666)
(0.3333333,0.5945349) (0.3361111,0.6028337) (0.3388889,0.6110642) (0.3416667,0.6192275) (0.3444444,0.6273247)
(0.3472222,0.6353569) (0.3500000,0.6433251) (0.3527778,0.6512302) (0.3555556,0.6590734) (0.3583333,0.6668556)
(0.3611111,0.6745776) (0.3638889,0.6822405) (0.3666667,0.6898451) (0.3694444,0.6973923) (0.3722222,0.7048829)
(0.3750000,0.7123179) (0.3777778,0.7196980) (0.3805556,0.7270241) (0.3833333,0.7342968) (0.3861111,0.7415171)
(0.3888889,0.7486856) (0.3916667,0.7558030) (0.3944444,0.7628702) (0.3972222,0.7698878) (0.4000000,0.7768564)
(0.4027778,0.7837769) (0.4055556,0.7906498) (0.4083333,0.7974757) (0.4111111,0.8042554) (0.4138889,0.8109895)
(0.4166667,0.8176784) (0.4194444,0.8243230) (0.4222222,0.8309237) (0.4250000,0.8374811) (0.4277778,0.8439958)
(0.4305556,0.8504683) (0.4333333,0.8568992) (0.4361111,0.8632890) (0.4388889,0.8696382) (0.4416667,0.8759474)
(0.4444444,0.8822170) (0.4472222,0.8884475) (0.4500000,0.8946395) (0.4527778,0.9007933) (0.4555556,0.9069096)
(0.4583333,0.9129886) (0.4611111,0.9190309) (0.4638889,0.9250370) (0.4666667,0.9310071) (0.4694444,0.9369419)
(0.4722222,0.9428416) (0.4750000,0.9487067) (0.4777778,0.9545376) (0.4805556,0.9603347) (0.4833333,0.9660984)
(0.4861111,0.9718291) (0.4888889,0.9775271) (0.4916667,0.9831929) (0.4944444,0.9888267) (0.4972222,0.9944290)
(0.5000000,1.0000000) (.54,1)
};
\fill[ink] (.25,.30685282) circle[radius=2pt];
\node[burnt,above left=-1pt] at (.195,.762) {$r=4$};
\node[pine,above left=-1pt] at (.28,.815) {$r=3$};
\node[ink,below right] at (.364,.675) {$r=2$};
\end{tikzpicture}
\caption{The deterministic function $\rho_D(1/(r\theta))$ for
$y=H^\theta$. At the marked point the observed prime squares
explain $1-\log 2$ of the limiting variance. Once a curve reaches
one, the variance left on a smaller scale still matters for
predicting the exact count.}\label{fig:clock}
\end{figure}

\subsect{Two changes of scale}
Once the proportion in Figure~\ref{fig:clock} reaches one, we can
still be a long way from knowing $N$. For squarefree integers
write $\rho=6/\pi^2$. At $y=\sqrt H$ the mean-square prediction
error is asymptotic to
\[
            \left(\rho-\frac{\rho^2}3\right)
                      \frac{\sqrt H}{\log\sqrt H}.
\]
At this cutoff each remaining prime square can remove at most
one site. The negative term comes from the variance of a
Bernoulli variable with a nonnegligible success probability.
The local law is still Gaussian, at this smaller scale. Much
later, at $y=cH/\log H$ with $c>0$ fixed, the number of
candidates to be removed converges to a Poisson law with mean
$\rho/c$. At this stage
the best prediction can be read from the Poisson probabilities.

\subsect{A budget for guessing}
For instance, take $B_H=\rho H/\log H$. At this cutoff the
limiting mean number of deletions is one. The best probability
of guessing the count exactly tends to $1/e$, about $36.8\%$.
But suppose we can spend this much \emph{on average}. Choose
the cutoff $2B_H/3$ with probability $3/5$, and $3B_H/2$
otherwise. In the first case guess the number of candidates
less one, in the second the number of candidates itself.
The two limiting means are $3/2$ and $2/3$. The limiting
success probability is therefore
\[
           \frac9{10}e^{-3/2}+\frac25e^{-2/3}
                         =0.40618\ldots .
\]
How close is this to the best possible probability if we
can inspect each new residue before deciding whether to stop?
Section~\ref{sec:decision} gives the answer, $0.40669\ldots$,
and solves the problem at every budget for all powers.

\subsect{What is observed}
There is a second way to see a great deal of arithmetic data.
For instance one can reveal $a\bmod p^2$ for \emph{all} primes
and try to predict the count of cubefree integers. This gives
the entire squarefree configuration. Yet the mutual information
with the cubefree count tends to zero. The conditional local
law holds even with these extra observations. Such statements
concern the probability space of natural frequencies. In a
bounded sample of integers, all the residues would identify
$a$. The finite-sample theorem in Section~\ref{sec:transfer}
uses only the small primes.

\subsect{Previous results}
The frequency interpretation uses the pattern law of Mirsky
\cite{Mir}, in the product model of random sieves
\cite{G,GH,ELR}. Hall \cite{Hall} identified the leading
variance for squarefree integers. Gorodetsky, Mangerel and
Rodgers \cite{GMR} proved Gaussian limits and a functional
limit with fractional Brownian motion for a large class of
sieves. Keraitis \cite[Theorems~1 and 2]{KP} obtained joint
independence in the limit at distinct power-free depths, also
at prime centres, and a power saving for the fluctuation of
moments conditional on lower digits. We build on his spectral
argument and its use of absolute estimates from \cite{GMR}.
Here the observed sigma-field changes with the cutoff. The
mass in the observed frequencies can account for nearly the
entire variance.

For independent resampling with a common probability at
all primes, see Vaseghi \cite{Vas} and Keraitis \cite{KE}.
The latter also studies the distribution of the number of
primes in a frequency support. Keraitis \cite[Section~8]{KT}
gives a Poisson--Dirichlet law for the ranked logarithms of
these primes, from which the Dickman curve follows, in both
the unrestricted and the units model. His formula (8.2) there
concerns supports \emph{entirely} above a cutoff. The
prediction error studied here includes all supports with
\emph{at least one} prime above it. Keraitis
\cite[Theorem~9.9]{KH} obtains a conditional functional
limit in a different experiment, conditioning on the walks
that perturb the phases. Our phases stay fixed while they
are revealed.

The unconditional local theorem at a single power and a
corresponding bridge were proved in \cite{Local}. We use the
progression estimates, exposure of pairs and splitting of
the large primes from that paper. Related uses of a common
band of primes and of isolated choices in perturbed sieves
appear in \cite[Sections~3.1--3.2]{KA} and
\cite[Section~5]{KD}. The new issues here include control at
every cutoff on the same event, a vanishing residual variance
on the original scale, and exact conditioning at several
depths. In particular a deletion negligible on one scale can
be a whole atom of another limiting law.

\subsect{Plan}
Section~\ref{sec:setup} states the joint theorem. After the
variance calculation we first study conditional moments, then
the last deletions. The two estimates on lattice characteristic
functions in Section~\ref{sec:fourier} lead to inversion and
bridges. Sections~\ref{sec:information}--\ref{sec:sheet}
treat the information gained, the optimal decision and
the evolution of the predictor.
We finish with quantitative comparisons of the arithmetic and
product models.

\section{The conditional law at all cutoffs}\label{sec:setup}

\subsect{Two product laws}
Take a finite nonempty set $\R$ of integer exponents at least
two and put $r_0=\min\R$, $R=\max\R$. For each prime $p$ choose
a phase $A_p$ modulo $p^R$, independently. We consider two laws,
the uniform law on each residue ring and the uniform law on
its units. A subscript $\mathrm u$ on $\pr,\E,\V$ will refer to
the first, unrestricted law. Put
\[
 \scr_r=\{n\in\mathbb Z:n\not\equiv A_p\bmod p^r
                                  \text{ for all }p\},\qquad
 S_r(h)=\#(\scr_r\cap(0,h]).
\]
Use linear interpolation between nonnegative integers for
counting paths. The sets are nested because the same $A_p$
is used at all depths. Write $\scr_{r,y}, S_{r,y}$ for the
set and count with just $p\le y$, and put
\[
   \rho_r=\prod_p(1-p^{-r})=\zeta(r)^{-1},\quad
   t_{r,y}=\prod_{p>y}(1-p^{-r}),\quad
   \widehat S_{r,y}(h)=t_{r,y}S_{r,y}(h).
\]
Under the unrestricted law $\widehat S_{r,y}$ is the conditional
expectation given $\Pcal_y=\sigma(A_p:p\le y)$. Under either law
we use this same observable predictor. For a fixed integer
$0\le k<r_0$ we will condition on
\begin{equation}\label{eq:data}
    \D_y=\Pcal_y\vee\G_k,\qquad
    \G_k=\sigma(A_p\bmod p^k:p\text{ prime}).
\end{equation}
At $k=0$ the extra field is trivial. For $p>y$ and $k\ge1$,
the remaining choices are independent uniform lifts of the
given residues. This specifies the conditional kernels we use.
Only integer cutoffs need be considered, since between primes
the data and the predictor are constant.

For $A_p\equiv-a\bmod p^R$, membership of $n$ tests the
$r$-freeness of $a+n$. On any fixed finite list of positions
the two product laws give the limiting frequencies for integer
and prime $a$, respectively. For integers use $1\le a\le X$, for primes $X<a\le 2X$.
Indeed the assertion with a fixed prime truncation follows
by the Chinese remainder theorem and, for primes, the prime
number theorem in fixed progressions. The integer tail is
bounded by counting multiples. For prime starting points,
for $p^r\le X^{1/2}$ use the Brun--Titchmarsh inequality
\cite{MV} in the class of the starting point when it is a
unit. A nonunit class is impossible for large $X$. This
bounds the probability for each such power by $O(p^{-r})$.
The larger powers together cost
$O(\log X\sum_{p^r>X^{1/2}}p^{-r})=o(1)$ by counting
all positive multiples up to $3X$. This proves the assertion
by first removing a fixed tail and then increasing the truncation.

\subsect{The scales}
For $r\in\R$ put $\xx=H^{1/r}$,
$\sigma_r^2=C_r\xx$ and
\begin{equation}\label{eq:scales}
 L_r(h,y)^2=\Vu(S_r(h)-\widehat S_{r,y}(h)),\quad
 L_r=L_r(H,y),\qquad
 D_r=\rho_r H\sum_{p>y}p^{-r}.
\end{equation}
Here $L_r$ is defined using the unrestricted law even in a
statement about units. The variance constant of
\cite[Propositions~1.7 and 1.9]{GMR}, with $\alpha=1/r$, is
\begin{equation}\label{eq:Cr}
 C_r=\frac{(2\pi)^\alpha}{\pi^2}
 \cos\left(\frac{\pi\alpha}2\right)
 \Gamma(1-\alpha)\zeta(2-\alpha)
 \prod_p\left(1-\frac2{p^r}+\frac2{p^{r+1}}-\frac1{p^2}\right).
\end{equation}
We shall take limits along sequences on which
\[
      y/\xx\longrightarrow a_r,\qquad D_r\longrightarrow d_r^*
                              \qquad (0\le a_r,d_r^*\le\infty)
\]
for each $r$. Every sequence has such a subsequence. Split
$\R$ into the Gaussian levels $\gy$ where $d_r^*=\infty$ and
the Poisson levels $\py$ where $d_r^*<\infty$. When $y\to\infty$,
\begin{equation}\label{eq:D}
     D_r\sim\frac{\rho_r H}{(r-1)y^{r-1}\log y}.
\end{equation}
In particular, $a_r<\infty$ implies $r\in\gy$.
If $y/\xx\to\infty$ then $D_{r'}\to0$ for all $r'>r$.
Thus at most one Poisson level can have positive limiting
intensity. At $y=c(H/\log H)^{1/(r-1)}$, it is $\rho_r c^{1-r}$.

The following functions describe Gaussian levels up to and
across $y=\xx$. Set $V_r(l)=\Vu S_r(l)$ at integers and
\begin{align}
 K_r(u)&=(1-\{u\})V_r(\lfloor u\rfloor)+\{u\}V_r(\lfloor u\rfloor+1)
          +\rho_r^2\{u\}(1-\{u\}),\label{eq:K}\\
 J_r(a,s)&=\int_a^\infty K_r(s/t^r)\dd t\qquad(0<a<\infty).
                                                        \label{eq:J}
\end{align}
For $0\le s\le1$ define
\[
 U_{r,a}(s)=
 \begin{cases}
      s^{1/r},&a=0,\\
      J_r(a,s)/J_r(a,1),&0<a<\infty,\\
      s,&a=\infty.
 \end{cases}
\]
Let $G_{r,a}$ be the centered continuous Gaussian process
starting at zero with stationary increments and variance
function $U_{r,a}$. Thus its covariance at $s,t$ is
$\tfrac12(U_{r,a}(s)+U_{r,a}(t)-U_{r,a}(|s-t|))$.
Existence and nondegeneracy are verified in
Section~\ref{sec:variance}. In particular, $B_r=G_{r,0}$
is standard fractional Brownian motion with Hurst parameter
$1/(2r)$, and $G_{r,\infty}$ is ordinary Brownian motion.

\begin{thm}\label{th:scale}
For Gaussian levels the following asymptotic equivalents hold.
In the first two lines $\theta=\log y/\log H$.
\[
\begin{array}{ll}
 \text{Condition} & L_r^2\\
 \midrule
 \limsup\theta<1/r & \sim C_r\xx w_r(\theta)\\[2pt]
 \theta\to1/r,\ y/\xx\to0 &
       \displaystyle\sim \frac{C_r\xx}{\log\xx}\log(\xx/y)\\[5pt]
 y/\xx\to a_r\in(0,\infty) &
       \displaystyle\sim\frac{\xx}{\log\xx}J_r(a_r,1)\\[4pt]
 y/\xx\to\infty & \sim D_r .
\end{array}
\]
For any $h/H\to s\in[0,1]$, $L_r(h,y)^2/L_r^2\to U_{r,a_r}(s)$.
\end{thm}

\subsect{Intervals and the lattice}
At level $r$ take $d_r\ge1$ disjoint intervals
$I_{ri}=(u_{ri},v_{ri}]$ in $(0,H]$, with integer endpoints,
in increasing order, of lengths $h_{ri}\ge cH$ for fixed $c>0$.
One may choose the intervals independently at different
levels, even taking the same interval everywhere. Let
$N_{ri}$ and $C_{ri}$ be the numbers of points of $\scr_r$
and $\scr_{r,y}$ in $I_{ri}$. Write $N=(N_{ri})$ and
$\widehat N_{ri}=t_{r,y} C_{ri}$. For integer arrays $j$ define
\[
 z_{ri}=(j_{ri}-\widehat N_{ri})/L_r\quad(r\in\gy),
 \qquad m_{ri}=C_{ri}-j_{ri}\quad(r\in\py).
\]
For scaled endpoints converging to $s_{ri},t_{ri}$, write
$\Lambda_r$ for the covariance matrix of the increments
of $G_{r,a_r}$ on $(s_{ri},t_{ri}]$, and $\Ga_{\Lambda_r}$
for its normal density. Let $\Pi_\lambda(m)$ be the Poisson
probability at $m$, zero at negative integers, with
$\Pi_0(m)=\ind_{\{m=0\}}$. For $\ell$ a multi-index on the
Gaussian coordinates, $\Delta^\ell$ denotes the corresponding
forward differences in $j$. Empty products are one.

\begin{thm}\label{th:joint}
Under either product law, for almost every realization of all
the phases, the following assertions hold under the conditional
laws given $\D_y$. They hold along every sequence just described,
with $H\to\infty$ and the limits of the cutoffs and endpoints
as above.
\begin{enumerate}
\item At the Gaussian levels consider the error paths
\[
    W_r(s)=\frac{S_r(Hs)-\widehat S_{r,y}(Hs)}{L_r},\qquad
                          0\le s\le1 .
\]
At the Poisson levels consider the measures
\[
    \mathcal M_r=\sum_{n\in(\scr_{r,y}\setminus\scr_r)\cap(0,H]}
                              \delta_{n/H}.
\]
Together these converge in law to independent $G_{r,a_r}$
and independent Poisson processes of intensities $d_r^*$,
all independent of one another. The topologies are the uniform
topology for paths and weak convergence of finite measures
on $[0,1]$ for the points. All fixed positive moments of
the supremum norms and total numbers of points converge.
\item Put $p_y(j)=\pr(N=j\mid\D_y)$. For every fixed $\ell$,
\begin{align}
 \sup_j\bigg|&
     \left(\prod_{r\in\gy} L_r^{d_r+|\ell_r|}\right)\Delta^\ell p_y(j)
           -\prod_{r\in\gy}\partial^{\ell_r}\Ga_{\Lambda_r}(z_r)
               \prod_{\substack{r\in\py\\1\le i\le d_r}}
                    \Pi_{d_r^*(t_{ri}-s_{ri})}(m_{ri})\bigg|
                 \longrightarrow 0 .                        \label{eq:joint}
\end{align}
\item Suppose $z_r$ converges at every Gaussian level and each
$m_{ri}$ at a Poisson level is eventually a fixed integer of
positive limiting probability. Given also $N=j$, the limits in
part 1 are conditioned on these increments and point counts.
The levels remain independent in the limit.
\end{enumerate}
\end{thm}

More explicitly, a Gaussian process $G$ with increment vector
$Z$ prescribed at $z$ is replaced by
\begin{equation}\label{eq:bridge}
      G(t)+\Cov(G(t),Z)(\Cov(Z))^{-1}(z-Z).
\end{equation}
In a Poisson interval with prescribed count $m$, the limit
consists of $m$ independent uniform points there, with order
ignored. Disjoint pieces are independent and the points
in the unobserved gaps retain their original law. The conditioning
in part 3 is possible for all large $H$ by part 2.

The single event of probability one in this statement permits
choices of cutoff or endpoints after observing a realization.
The kernels being evaluated are always the indicated kernels
at those indices. If the cutoff is a stopping time for
\eqref{eq:data}, evaluation at it is conditioning on the
stopped sigma-field, by splitting according to the stopping
index. An arbitrary choice made with knowledge of future phases
need not have this interpretation.

\subsect{Information on all scales}
Let $\Sigma_r$ denote the increment covariance of $B_r$ at the
same limiting endpoints. For $r\in\gy$ define
\[
  e_r=d_r\log L_r+
                \tfrac12\log((2\pi e)^{d_r}\det\Lambda_r).
\]
For $r\in\py$ put
\[
  e_r=\sum_{i=1}^{d_r}\Ent(\Po(d_r^*(t_{ri}-s_{ri}))) .
\]
The entropy of a point mass is zero. Write
$\Ent(N\mid\D_y)$ for the average entropy of the conditional
law and $I(N;\D_y)=\Ent(N)-\Ent(N\mid\D_y)$.

\begin{thm}\label{th:entropy}
For deterministic intervals and cutoffs as in
Theorem~\ref{th:joint}, under either law,
\begin{align*}
 \Ent(N)&=\sum_{r\in\R}\left(d_r\log\sigma_r+
                    \tfrac12\log((2\pi e)^{d_r}\det\Sigma_r)\right)+o(1),\\
 \Ent(N\mid\D_y)&=\sum_{r\in\R} e_r+o(1).
\end{align*}
Now allow any almost surely finite stopping time $\tau$
taking values in $\{1,2,3,5,7,\ldots\}$ (one and the primes)
for the observations~\eqref{eq:data}. Use deterministic intervals.
Uniformly in the stopping rule,
\begin{align}
 \Ent(N\mid\D_\tau)&=\sum_r\E F_r(H,\tau)+o(1),\label{eq:allstop}\\
 I(N;\D_\tau\mid\tau,[\widehat N(\tau)])&=o(1),\label{eq:suff}
\end{align}
where $[\cdot]$ rounds each entry to a nearest integer with
a fixed rule for ties. The deterministic function $F_r$ is
given below. In particular, if $\tau\le H^b$ for fixed
$0\le b<1/R$, then with $\theta_\tau=\log\tau/\log H$,
\begin{equation}\label{eq:stop}
 I(N;\D_\tau)=-\tfrac12\sum_r d_r\,\E\log w_r(\theta_\tau)+o(1).
\end{equation}
\end{thm}

To evaluate the entropy at an arbitrary cutoff, let
$\Lambda=\Lambda_r(H,y)$ use the actual scaled endpoints
and the parameter $y/\xx$ in the definition of $\Lambda_r$.
Set
\begin{equation}\label{eq:F}
 F_r(H,y)=\sum_i\Ent(\Po(L_r^2\Lambda_{ii}))
             +\frac12\log\frac{\det\Lambda}{\prod_i\Lambda_{ii}} .
\end{equation}
This convenient interpolation agrees with $e_r$ up to
$o(1)$ along every sequence with the prescribed limits.
At large variances the Poisson entropy gives the Gaussian
entropy to this accuracy and the determinant corrects for
correlations. At bounded variances the increments become
independent and the first term gives the entropy of the
remaining deletions.

Thus the cutoff and the rounded predictions retain asymptotically
all information relevant to these counts, even if we decide
when to stop by inspecting the data. At the critical scale itself, for a single count in the
whole window and $y/\xx\to a\in(0,\infty)$, the formula gives
\[
      I(N;\D_y)=\tfrac12\log\log\xx+
                         \tfrac12\log(C_r/J_r(a,1))+o(1).
\]
Theorem~\ref{th:main} follows from the variance calculation
below and Theorems~\ref{th:scale}--\ref{th:entropy}. For
$\theta\ge1/r$ the divergence also follows from monotonicity
by taking fixed smaller exponents tending up to $1/r$.
The uniform statement in \eqref{eq:one} follows by taking
subsequences on which the exponents converge.

\section{Variance and the largest prime factor}\label{sec:variance}

Fix one level $r$ in this section. Write $\rho=\rho_r$,
$\alpha=1/r$, $x=H^\alpha$, $S=S_r$, $V=V_r$,
$t_y=t_{r,y}$ and $L(h,y)=L_r(h,y)$. We work under the
unrestricted law throughout the section. Take counting
lengths $h$ to be integers until the interpolation step. One input from
\cite[Propositions~1.7 and 1.9, Theorem~1.10]{GMR} is
\begin{equation}\label{eq:base}
     V(h)\sim C_r h^\alpha,\qquad
     \Eu|S(h)-\rho h|^q\ll_{q,r} h^{q\alpha/2}\quad(h\ge1)
\end{equation}
for every positive even integer $q$. The semigroup generated
by the $p^r$ is the set of all $r$th powers, with counting
function $\lfloor x^\alpha\rfloor$ at argument $x$.
The limiting moments for a fixed length are those of our
product law by the finite-list interpretation.

\subsect{The explained variance}
Set $\psi(u)=\{u\}(1-\{u\})$, $P^+(1)=1$ and let $P^+(d)$
be the largest prime factor of $d>1$. Write
\[
    A_y=t_y^2\prod_{p\le y}(1-2p^{-r}),\qquad
    g(d)=\mu^2(d)\prod_{p\mid d}(1-2p^{-r})^{-1}.
\]

The identity below is the unthinned specialization of
the calculation in \cite[(6.1)]{KT} with prime marks
$\ind_{\{p\le y\}}$. For a common mark see
\cite[Proposition~2.1]{Vas} and \cite[(6)]{KE}.
The summands depend on $y$ through $A_y$. They are
distinct from the orthogonal energies used later.

\begin{lem}\label{lem:smooth}
For every integer $h\ge1$,
\begin{equation}\label{eq:smooth}
   \Vu\widehat S_{r,y}(h)
          =A_y\sum_{P^+(d)\le y}g(d)\psi(h/d^r).
\end{equation}
Uniformly in $y\ge1$ as $H\to\infty$,
\[
   \Vu\widehat S_{r,y}(H)
        = C_r x\big(v_r(\log y/\log H)+o(1)\big).
\]
\end{lem}

\begin{proof}
The two-site term for $i,j$ in the second moment is
\[
 t_y^2\prod_{p\le y}(1-2p^{-r}+p^{-r}\ind_{\{p^r\mid i-j\}})
      = A_y\sum_{\substack{P^+(d)\le y\\d^r\mid i-j}}g(d)d^{-r}.
\]
Replacing $\ind_{\{d^r\mid i-j\}}$ by $d^{-r}$ gives $\rho^2$.
For any modulus $D$, the sum of squares of the class sizes
on $(0,h]$ is $h^2/D+D\psi(h/D)$, by the two possible
roundings of $h/D$. Subtraction gives \eqref{eq:smooth},
also valid at $y=\infty$ by convergence of projections and
the summable tail.

Take a subsequence with $\log y/\log H\to\theta\in[0,\infty]$.
For every fixed $u>0$ the Dickman theorem on smooth numbers
(see \cite[(1.1)]{Gor}) gives
\[
       x^{-1}\#\{d\le ux:P^+(d)\le y\}\longrightarrow u v_r(\theta),
       \qquad v_r(\infty)=1 .
\]
At zero use monotonicity and then let a fixed positive exponent
decrease to zero. The weighted limit with weight $g$ is
$u v_r(\theta) G$, where $G=\sum_{n\ge1}(g*\mu)(n)/n>0$.
Indeed the convolution with the M\"obius function is
$O(p^{-r})$ at $p$, equals $-g(p)$ at $p^2$ and vanishes at
higher powers. The series converges absolutely with a positive
Euler product. For $\theta>0$ each fixed $n$ is eventually
allowed, and the remaining factor of $d$ is counted up to
$ux/n$. Apply dominated convergence. At $\theta=0$ use
$g\ll_r1$.

With $h=H$ and after division by $x$, the portions $d<\eps x$
and $d>Mx$ of \eqref{eq:smooth} contribute $O_r(\eps)$ and
$O_r(M^{1-r})$. On the intervening compact range use continuity
of $s\mapsto\psi(s^{-r})$. For $\theta>0$ the limit is
\[
        v_r(\theta)A_\infty G\int_0^\infty\psi(s^{-r})\dd s.
\]
For $\theta=0$ the bound on $A_y$ gives a zero limit. Taking
$y=\infty$ identifies the constant by \eqref{eq:base}.
Subsequences give the asserted uniformity.
\end{proof}

Since the prediction is an orthogonal projection, the lemma
gives the first assertion of \eqref{eq:main} and the first
line of Theorem~\ref{th:scale}. To obtain an equivalent
when the prediction accounts for almost the full variance
we compute the residual directly.

\subsect{The contribution of a single prime}
Expand $S(h)-\rho h$ in the orthonormal characters of the
product of residue rings. The support of a character will
mean the squarefree product $d$ of the primes on which it is
nontrivial. On support $d>1$ the translation frequencies
are distinct nonzero fractions $a/d^r$ modulo one by the
Chinese remainder theorem. The coefficient for a single
site has modulus
\[
       \rho\prod_{p\mid d}(p^r-1)^{-1}\le d^{-r}
\]
by expansion of the local indicator. Thus the energy (sum of
squared coefficients) of the count on support $d$ is at most
\begin{equation}\label{eq:energy}
     d^{-2r}\sum_{a=1}^{d^r-1}
              \left|\sum_{n=1}^h e^{2\pi i an/d^r}\right|^2
       =\psi(h/d^r)\le\min(1,h/d^r).
\end{equation}
The projection on $\Pcal_y$ retains precisely the supports
with $P^+(d)\le y$.

Let $E_p(h)$ be the energy over all supports divisible by $p$.
This is the expected variance in the phase of $p$ when all
other phases are fixed. Use a subscript $-p$ for the sieve
omitting $p$. Write $z=h/p^r$ and let $l$ be a random rounding
of $z$ to one of its two adjacent integers, with $\E l=z$.
Then
\begin{equation}\label{eq:Ep}
 E_p(h)=\E_l V_{-p}(l)+\rho_{-p}^2\psi(z)-V_{-p}(h)/p^{2r},
 \qquad \rho_{-p}=\rho/(1-p^{-r}).
\end{equation}
Indeed the count removed by $p$ lies on a progression of
length $l$. When that progression is fixed the remaining
sieve on its indices has its original law, by invertibility
of the step modulo the other prime powers. This gives the
first two terms by total variance. The mean of the removed
count given the other primes is $p^{-r}S_{-p}(h)$, giving
the subtracted term.

By projection, $(1-p^{-r})^2 V_{-p}(h)\le V(h)$, and adding
the omitted prime in each one- or two-site test gives
$|V_{-p}(l)-V(l)|\ll l^2 p^{-r}$. Thus
\begin{align}
 E_p(h)&\ll\min(z,z^\alpha),\label{eq:Epup}\\
 E_p(h)&=K_r(z)+O_r((z+z^2)p^{-r}+h^\alpha p^{-2r}). \label{eq:EpK}
\end{align}
For the first estimate use $\E l^\alpha\le z^\alpha$ and
$l^\alpha\le l$. For the second use $\E l^2\le z+z^2$.
The function $K_r$ of \eqref{eq:K} is continuous and
\begin{equation}\label{eq:Kfacts}
 K_r(z)=\rho z-\rho^2 z^2\ (0\le z\le1),\qquad
 K_r(z)\sim C_r z^\alpha\ (z\to\infty),\qquad
 K_r(z)\asymp_r\min(z,z^\alpha).
\end{equation}
For positivity at positive integers use \eqref{eq:smooth}
with $y=\infty$ and a prime $d$ with $d^r>h$.

\begin{lem}\label{lem:resvar}
Let $0<\eta\le1/(64R)$. For $y\ge x^{1-\eta}$ and
$0\le h\le H$,
\begin{equation}\label{eq:sumK}
 L(h,y)^2=\sum_{p>y}K_r(h/p^r)+O(x^{1-\delta})
\end{equation}
with some $\delta>0$. For $1\le y\le Ax$ and fixed $A\ge1$,
write $F(x,y)=\min(1,(1+\log^+(x/y))/\log(2y))$. Then
\begin{equation}\label{eq:control}
 L(H,y)^2\asymp_A x F(x,y),\qquad
 L(h,y)^2\ll_A h^\alpha F(x,y).
\end{equation}
Here and below implicit constants may depend on the fixed
exponents.
\end{lem}

\begin{proof}
The sum $\sum_{p>y} E_p(h)$ counts some supports more than
once. A support with $l$ primes above $y$ has excess
$(l-1)_+\le\binom l2$. Hence by \eqref{eq:energy} the
overcount is at most
\begin{equation}\label{eq:surplus}
   \sum_{y<p<q}\sum_{a\ge1}\frac H{(pqa)^r}
                  \ll H\left(\sum_{p>y}p^{-r}\right)^2 .
\end{equation}
The sum of errors in \eqref{eq:EpK} is
$O((H+x)y^{1-2r}+H^2y^{1-3r})$. At $y=x^{1-\eta}$
these bounds are $O(x^{1-\delta})$, using
$2-r+2(r-1)\eta<1$ for \eqref{eq:surplus}.

For $x^{1-\eta}\le y\le Ax$ and $h=H$, the sum
in \eqref{eq:sumK} is comparable to $xF(x,y)$. Indeed the
primes in $(2Ax,4Ax]$ alone give $\gg_A x/\log x$.
Below $x$ use \eqref{eq:Kfacts} and
\[
     \sum_{y<p\le x}p^{-1}
          =\log(\log x/\log y)+O(1/\log y) \qquad(2\le y\le x)
\]
by Mertens' theorem. Above $x$ the tail is $O(x/\log x)$.
This proves both bounds at $H$ in this range. For smaller
$y$ use monotonicity of the residual variance, its value
at $x^{1-\eta}$ and \eqref{eq:base}.
For the upper bound at any $h$, sum \eqref{eq:Epup} above
$y$, splitting at $h^\alpha$. When $y\ge h^\alpha$ this
gives $O(h y^{1-r}/\log(2y))\ll h^\alpha/\log(2y)$
for $y\ge2$. Otherwise the same summation as before
and $L(h,y)^2\le V(h)$ suffice.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:scale}]
When $y/x\to a\in(0,\infty)$, \eqref{eq:sumK} and the prime
number theorem give
\[
       \frac{\log x}{x} L(h,y)^2\longrightarrow J_r(a,s)
                         \qquad(h/H\to s).
\]
To see this first integrate over $p/x$ bounded above and
bounded away from zero, then use \eqref{eq:Kfacts} and partial
summation for the tail. In particular,
\begin{equation}\label{eq:crossover}
    J_r(a,s)=\frac{\rho a^{1-r}}{r-1}s
              -\frac{\rho^2 a^{1-2r}}{2r-1}s^2\quad(a\ge1).
\end{equation}

Suppose $y/x\to0$, $\log y/\log x\to1$ and $s>0$. On
$y<p\le x/B$, for $B$ sufficiently large, we can replace
$K_r(h/p^r)$ by $C_r h^\alpha/p$ with arbitrarily small
relative error. The sum of reciprocals there is asymptotic
to $\log(x/y)/\log x$ by Mertens' theorem, since
$\log(x/y)\to\infty$. The remaining terms contribute
$O_B(x/\log x)$. This gives the second line of the theorem
and the claimed variance ratio. If $y/x\to0$ and
$\limsup\log y/\log H<1/r$, apply Lemma~\ref{lem:smooth}
at $H$ and $h$ instead. In both cases $s=0$ follows by
\eqref{eq:control}. These cases cover $a=0$ by subsequences.

If $y/x\to\infty$, the terms in \eqref{eq:EpK} have
$z<1$. Sum the first identity of \eqref{eq:Kfacts} and
compare \eqref{eq:surplus} and the errors of \eqref{eq:EpK}
directly with $D_r$. The ratio of the quadratic contribution
to $D_r$ is $O(H/y^r)$, that of \eqref{eq:surplus} is
$O(\sum_{p>y}p^{-r})$, and the other errors have ratio
$O(y^{-r}+Hy^{-2r})$. Thus $L(h,y)^2=(s+o(1))D_r$.

Finally, linear interpolation of the paths changes the
residual at an integer part by a fraction of a single-site
residual. Its standard deviation is bounded by one, uniformly
in the cutoff. This proves the same ratio limits at all real
times when $L(H,y)\to\infty$. For $y/x\to\infty$ even at
bounded $D_r$, the one-site residual variance is
$\rho(1-t_y)\le\sum_{p>y}p^{-r}$ by the Bernoulli law
at a surviving site.
This is $O(D_r/H)$, so the relative scale comparison also
survives interpolation there.
\end{proof}

\subsect{Nondegeneracy}
For a lattice of spacing $t^r$, choose a uniform translate
over a period. Independently keep a stationary unrestricted
$r$-free sieve on its indices. The resulting count on any
interval of length $s$ has variance $K_r(s/t^r)$ by the two
roundings. Consequently the polarization of $J_r(a,\cdot)$
is positive semidefinite. It is strictly positive on a list
of disjoint intervals of positive length. Indeed the part
$t\ge\max(a,2)$ includes single hits on each interval and
a miss, all of positive probability. Continuity of the
Gaussian process follows by the usual moment criterion
since $J_r(a,s)\ll_a s$ for fixed $a>0$.
At $a=0$ strict positivity follows by representing
$|s|^\alpha$ as a positive multiple of
$\int_{\mathbb R}|e^{isu}-1|^2|u|^{-1-\alpha}\dd u$.
In a linear combination of exponential differences on
disjoint intervals, the leftmost endpoint with nonzero
coefficient cannot cancel. At $a=\infty$ it follows by
independence of Brownian increments.
The same split at a large argument of $K_r$ as above gives
$J_r(a,s)\sim C_r s^\alpha\log(1/a)$ for fixed $s>0$ as
$a\downarrow0$. At zero lengths use monotonicity of the
\emph{bound} $K_r(z)\ll\min(z,z^\alpha)$ in the integral.
Together with \eqref{eq:crossover} this yields continuity of
$U_{r,a}(s)$ on the compactified parameter set. In particular
the covariance matrices of the increments in
Theorem~\ref{th:joint} have a uniform positive lower
eigenvalue for lengths bounded below.

\section{Removing the observed frequencies}\label{sec:spectrum}

Work first under the unrestricted law. Use $h$ as window length
in this and the next section. At level $r$ write $Z$ for a
fixed real linear combination of centered counts on intervals
in a window of $h$ integers, divided by $\sqrt{C_r h^{1/r}}$.
The number of terms and their coefficients are fixed. The estimates
are uniform in the origin of the window and its integer endpoints.
Write $u(\xi)$ for the Fourier coefficients of $Z$. The
characters can be indexed by their translation frequencies
$\xi\bmod1$. Indeed at a prime the frequency specifies
the coefficient of the local character modulo $p^r$ by the
Chinese remainder theorem. A nonzero frequency of support
$d$ is of the form $a/d^r$ with $p^r\nmid a$ at each $p\mid d$.

We use an absolute pairing estimate of Keraitis. We give
the form needed here and explain its dependence on the estimates
of Gorodetsky, Mangerel and Rodgers, in particular the uniformity
under deletion of frequencies.

\begin{lem}[{\cite[Lemma~7]{KP}}]\label{lem:wick}
At any fixed even order $2m$, consider the tuples
of nonzero frequencies with $\sum_i\xi_i=0\bmod1$.
Keep those that can be arranged in opposite pairs with
distinct supports from pair to pair. On all other tuples
\[
                \sum\prod_{i=1}^{2m}|u(\xi_i)|\ll_m h^{-\delta_m}
\]
for some $\delta_m>0$. The bound persists under any further
restriction and for finite projections.
\end{lem}

\begin{proof}[Details of the input]
At support $d$ put $q=d^r$. The coefficient is bounded by
$C h^{-1/(2r)}F_h(\xi)/q$, where
$F_h(\xi)=\min(h,\|\xi\|^{-1})$ and $\|\cdot\|$ denotes
distance to an integer. This follows from the same single-site
calculation as \eqref{eq:energy} and the geometric sum. It uses
only the number of intervals and their weights. For $m>1$,
the sum of the products of $F_h(\xi_i)/q_i$ over tuples
whose supports cannot be paired or where a support occurs
at least three times is $O(h^{m/r-\delta})$ for some
$\delta>0$. This is the positive majorant bounded in the proof
of \cite[Theorem~6.1, p.~30 of v3]{GMR}, using their
Lemmas~5.3--5.4 and Propositions~5.6 and 5.9. Here the set
of moduli in their notation is $\{p^r\}$ and each label $q_i$
belongs to the set of $r$th powers of squarefree integers.
For $m=1$ there is no exceptional tuple.

When the supports occur twice each, a pair on label $q$
may have a nonzero frequency sum $b/q$. To recall the
argument of \cite{KP}, let $j$ be the number of these
nonzero sums. Either $j=0$ or $j\ge2$. For one nonzero
sum, discard all restrictions inside the pair except that
the two frequencies be nonzero on the grid. The resulting
convolution $J(b,q)$ of $F_h$ on that grid, with zero set
to zero, satisfies
\[
     J(b,q)\ll q\log(2q)F_h(b/q),\qquad
     \sum_{b\bmod q}J(b,q)\ll q^2\log^2(2q).
\]
Indeed one of the two distances to integers is at least
$\|b/q\|/2$ and the sum on the punctured grid is
$O(q\log(2q))$. For labels $q_1,\ldots,q_j$ of least
common multiple $l$, the sum of the products
$J(b_i,q_i)/q_i^2$ with nonzero $b_i/q_i$ adding to zero
is at most
\[
       O_j\left(\frac{h^{j/2}}{l}\prod_i\log(2q_i)\right).
\]
This is \cite[Lemma~4.1]{GMR} applied to $F_h$ with
$G_0(q)=Ch$, by the sum of its squares on a punctured grid.
There are $O_j(l^{o(1)})$ choices at each $l$, itself the
$r$th power of a squarefree integer. For $l\le h^{j/2}$
instead use the second convolution bound without the
zero-sum condition. Summing the two ranges, by partial
summation in the upper range, gives $O_j(h^{j/(2r)+o(1)})$.
The $m-j$ opposite pairs have total weight
$O(h^{(m-j)/r})$ before normalization by \eqref{eq:base}.
Division by $h^{m/r}$ gives the required saving.
All the bounds used for exceptional terms are absolute.
\end{proof}

The unrestricted sum over the retained tuples is bounded by
the number of pairings times $(\Eu Z^2)^m$. In particular
the expansions can be made with finitely many primes and
passed to the limit. At fixed $h$ the corresponding conditional
expectations of $Z$ converge in every finite $L^q$ as well,
since $Z$ is bounded for fixed $h$.

\subsect{A bound uniform in the cutoff}
In this paragraph fix a level $r$. In the group of frequencies
at this level take the quotient by the subgroup corresponding
to $\Pcal_y\vee\G_{r-1}$. The subgroup consists of frequencies
with arbitrary coordinates up to $y$ and denominators
dividing $p^{r-1}$ locally above $y$. Keraitis
\cite[Lemma~6]{KP} bounded the mass of a coset for a fixed
depth of observation at every prime. At a moving cutoff the
zero coset may carry most of the energy. We subtract
$\Eu(Z\mid\Pcal_y)$ first, even when the data also include
some lower digits.

\begin{lem}\label{lem:coset}
Let $U=Z-\Eu(Z\mid\Pcal_y)$, with coefficients $u_y(\xi)$.
Uniformly in $y\ge1$ and in cosets $c$ of the above subgroup,
\[
             \sum_{\xi\in c}|u_y(\xi)|^2
                        \ll\exp(-c_r\sqrt{\log h})
\]
for a constant $c_r>0$.
\end{lem}

\begin{proof}
Write $s$ for the product of the primes $p>y$ where the
coset has a nonzero quotient coordinate. Every support in
this coset has form $asb$, where $P^+(a)\le y$ and all
primes of $b$ exceed $y$ and are prime to $s$. For $s=1$,
$U$ has no terms with $b=1$. At each prime in $b$ the
frequency has denominator dividing $p^{r-1}$. Thus at
fixed support we may sum over the entire nonzero grid
of denominator $D=(as)^r b^{r-1}$ for an upper bound.
The sum of squares of $F_h$ on it is $O(D\min(h,D))$.
With $x=h^{1/r}$ the mass at this support is at most
\begin{equation}\label{eq:cg}
     C x^{-1} b^{-2}\min(1,h/D)
        \le C x^{-1} b^{-2}\min(1,(x/(as))^r).
\end{equation}
Summing the last minimum over all $a$ costs $O_r(x/s)$,
including when $s>x$. Thus the mass is $O(1/y)$, since
either $s>y$, or $s=1$ and $\sum_{b>y}b^{-2}\ll1/y$.

It remains to obtain a bound for $y\le\exp(\sqrt{\log h})$.
For large $h$ take $\beta=1-1/\sqrt{\log h}$. Summing over
$b$ and using smoothness of $a$, the mass is at most
\[
   C x^{\beta-1}\prod_{p\le y}(1-p^{-\beta})^{-1}
                      \ll_r\exp(-c_r\sqrt{\log h}).
\]
The product costs at most a fixed power of $\log h$ by
Mertens' theorem since $p^{1-\beta}\le e$ there.
\end{proof}

\begin{lem}\label{lem:fixed}
For $U$ as in Lemma~\ref{lem:coset} and each integer $m\ge1$,
\[
 \|\Eu(U^m\mid\Pcal_y\vee\G_{r-1})-\mu_m(\Eu U^2)^{m/2}\|_2
                    \ll_m e^{-c_m\sqrt{\log h}},
\]
where $\mu_m$ is the standard normal moment and $c_m>0$.
\end{lem}

\begin{proof}
Expand the variance of the conditional moment. Besides
the zero-sum condition at order $2m$, the sum of the
first $m$ frequencies belongs to the observed subgroup
and is nonzero. The zero frequency of $U^m$ disappears
by subtraction of the squared mean. By Lemma~\ref{lem:wick}
we need only treat the retained tuples. At least one pair
meets both halves. After fixing the other pairs, the
frequency of this pair in the first half belongs to a
specified coset. The pair has weight $|u_y(\xi)|^2$ since
$U$ is real. Use Lemma~\ref{lem:coset} for this pair and
Parseval for the rest.

For the unconditional moment of even order $m$, the retained
pairing is unique. Dropping the requirement that different
pairs have distinct supports costs $O_m(h^{-1/r})$ by
\eqref{eq:energy} after normalization, using the triangle
inequality on each support for our fixed combination. This
gives the stated main term with an error saving a power.
For odd $m$, bound the square of the absolute sum over
zero-sum tuples of length $m$ by the corresponding sum
of order $2m$ with the first half summing to zero. Every
retained pairing has a pair crossing between halves. Its
frequency is now fixed completely by the other pairs, so
the same support bound suffices. Combining the two estimates
proves the lemma.
\end{proof}

\subsect{Several levels}
Let now $Z$ be a fixed finite vector of normalized centered
counts at the various levels, still on intervals in a window
of $h$ integers with each normalization $\sqrt{C_r h^{1/r}}$.
Put $M_y=\Eu(Z\mid\Pcal_y)$. Use the same formula for $M_y$
in the units model, with $\widehat S_{r,y}$ in the counts.
Let $Q_y$ be a centered Gaussian vector, independent of the
data, with independent blocks across levels and with covariance
in each block equal to the unrestricted covariance of the
corresponding block of $Z-M_y$. For a polynomial $f$ of the
vector set $g_y(z)=\E f(z+Q_y)$.

Under the unrestricted law, for any fixed $1\le q<\infty$
and some $c>0$,
\begin{equation}\label{eq:fixed}
    \|\Eu(f(Z)\mid\D_y)-g_y(M_y)\|_q
                    \ll_{q,f} \exp(-c\sqrt{\log h}).
\end{equation}
Indeed, first take monomials in $Z-M_y$. At any one level
polarize Lemma~\ref{lem:fixed}. Proceed downwards from the
largest exponent. All lower-level factors are measurable
with respect to $\Pcal_y\vee\G_{r-1}$, which contains $\D_y$.
For their product $P$ and a monomial $T$ at the current level
with Gaussian moment $a$, the error in $L^1$ is bounded by
\[
 \|\Eu(P(T-a)\mid\D_y)\|_1\le
       \|P\|_2\,\|\Eu(T\mid\Pcal_y\vee\G_{r-1})-a\|_2.
\]
The first factor is bounded by \eqref{eq:base},
H\"older and Jensen. All fixed higher norms are bounded
as well, so interpolation gives the estimate in each $L^q$
with a possibly smaller $c$. This proves the assertion for
residual monomials. Expand $f$ after adding back the observed
$M_y$, using H\"older once more, to obtain \eqref{eq:fixed}.

\section{A maximal estimate for conditional moments}\label{sec:max}

The bound \eqref{eq:fixed} does not allow a union over a
power of $h$ different cutoffs. Instead we divide the filtration
according to the variance already explained. Two martingales
are involved, one for the polynomial and one for the prediction.

\begin{prop}\label{prop:max}
Use the vector notation of the preceding section. For each
fixed polynomial $f$, $A>0$ and $1\le q<\infty$ we have under
either product law
\begin{equation}\label{eq:max}
 \left\|\sup_{y\ge1}\left|\E(f(Z-M_y)\mid\D_y)
                        -\E f(Q_y)\right|\right\|_q
                         \ll_{f,A,q} (\log(2h))^{-A}.
\end{equation}
The bound is uniform over intervals and origins as above.
In particular the deterministic matrices in $Q_y$ are the
same for both laws.
\end{prop}

\begin{proof}
\subsect{The unrestricted law}
First prove the maximal estimate with the difference in
\eqref{eq:fixed}. The process $M_y$ is a martingale for
$\Pcal_y$. Its variance $v(y)=\Eu|M_y|^2$ increases from
zero to $O(1)$. The covariance matrices of $Q_y$ decrease
in positive semidefinite order, with trace differences given
by the changes in $v$. Both facts follow by orthogonal
projection, separately within each level for the second.

Fix $\Delta=(\log(2h))^{-B}$ with $B$ to be chosen. Group
the indices according to $\lfloor v(y)/\Delta\rfloor$.
There are $O(1+\Delta^{-1})$ consecutive groups. Use as
indices 1 and the successive primes. Within each group
$[a,b]$ the change in $v$ is at most $\Delta$. Include the
limiting projection in the final group if needed. A large
jump in $v$ lies between two groups.

For each component, $M_b-M_a$ keeps the frequencies that
enter between the two projections. Its moment at any fixed
even order $2m$ is $O_m(\Delta^m+h^{-\delta_m})$ by
Lemma~\ref{lem:wick}. Indeed the opposite pairs give at
most a constant times the $m$th power of the second moment.
Thus for each fixed $p>1$ Doob's inequality gives
\[
       \left\|\sup_{a\le y\le b}|M_y-M_a|\right\|_p
                             \ll_p\Delta^{1/2}.
\]
The supremum of $|M_y|$ over the entire filtration has bounded
moments of all fixed orders by \eqref{eq:base} and Doob's
inequality. The function $g_y(z)$ in \eqref{eq:fixed} is
polynomial in $z$ and the entries of the covariance of $Q_y$.
The change in each such entry is at most $\Delta$ inside the
group. H\"older's inequality therefore gives
\[
       \left\|\sup_{a\le y\le b}|g_y(M_y)-g_a(M_a)|\right\|_p
                          \ll_{p,f}\Delta^{1/2}.
\]
Now $\Eu(f(Z)\mid\D_y)-g_a(M_a)$ is a martingale for $\D_y$
on $[a,b]$. At $b$ its $L^p$ norm is $O_{p,f}(\Delta^{1/2})$
by the last estimate and \eqref{eq:fixed}. Apply Doob's
inequality again and then take a maximum over groups by
summing $p$th moments. With $p>\max(q,2)$ the resulting
$L^q$ error is $O(\Delta^{1/2-1/p})$. Choosing $B$ sufficiently
large proves the maximal estimate for \eqref{eq:fixed}.
Expand $f(Z-M_y)$ and use H\"older and the bounded moments
of $\sup_y|M_y|$ once more. The polynomial main terms
combine to give $\E f(Q_y)$, proving \eqref{eq:max}.

\subsect{Units}
For $k\ge1$, truncate the phases to $p\le h^D$, $D$ a
sufficiently large constant. In the predictor truncate only
the sieve in $S_{r,y}$, keeping the same deterministic
$t_{r,y}$. Under either law the probability that an omitted
prime hits the window at any level is
$O(h\sum_{p>h^D}p^{-r_0})$, uniformly in the origin. Off
this one event all the variables agree for every cutoff.
The test is bounded by a fixed power of $h$. Apply Doob's
inequality to the successive conditional probabilities of
the event, in an exponent larger than $\max(q,1)$. This
makes the error in the maximal estimate smaller than
any prescribed power of $h^{-1}$ on choosing $D$ large
enough, under each law.

For the truncated test the conditional moments are precisely
the same functions of the data under the two laws, on data
allowed by the units. All lifts of an observed unit are
units. The density for the remaining finite comparison
is bounded by
$\prod_{p\le h^D}(1-1/p)^{-1}\ll_D\log h$
for $h\ge2$. The power of the logarithm thus lost in
\eqref{eq:max} is harmless. At $k=0$ condition the result
for $k=1$ again on $\Pcal_y$. The predictor and comparison
moments are $\Pcal_y$-measurable. The absolute error is
bounded by the conditional expectation given $\Pcal_y$
of the supremum of the errors for $k=1$. Use Doob's
inequality one last time.
\end{proof}

\subsect{Tightness with a changing scale}
We record two consequences for the joint law of the paths.
For the first, normalize the residual at each level by
$\sigma_r$ and allow all $y$. For the second, at the levels
with $y\le A\xx$ use $L_r$, a potentially smaller scale.

\begin{cor}\label{cor:paths}
For almost every realization, along every sequence with
$\log y/\log H\to\theta\in[0,\infty]$, the conditional laws of
\[
       \left(\frac{S_r(H\,\cdot)-\widehat S_{r,y}(H\,\cdot)}
                        {\sigma_r}\right)_{r\in\R}
\]
converge to those of independent $\sqrt{w_r(\theta)}B_r$,
taking $w_r(\infty)=0$. At levels with $y/\xx\to a_r<\infty$,
normalization by $L_r$ instead gives the independent
$G_{r,a_r}$. Convergence is in the uniform topology, with
all fixed positive moments of the uniform norms.
\end{cor}

\begin{proof}
Let $T=2^n$ and first take $H=T$. For observations at fixed
rational times, rounded down to grid points, apply
Proposition~\ref{prop:max} to all monomials. In the second
normalization $\sigma_r/L_r\ll_A\sqrt{\log T}$ by
\eqref{eq:control}, which can be absorbed by the arbitrary
logarithmic saving. For each monomial the expectation of
the maximum error can thus be made $O((1+n)^{-3})$.
Summability gives simultaneous almost sure convergence
of all the conditional moments to their Gaussian comparison
terms, uniformly over the allowed cutoffs. Polarization
using stationary increments under the unrestricted law
gives the limiting covariances by Lemma~\ref{lem:smooth}
or Theorem~\ref{th:scale}. Gaussian laws, including degenerate
ones, are determined by their moments.

For one residual path $W$ at either normalization choose an
even $q>2r$ and $0<\epsilon<q/(2r)-1$. Put
\[
    A_T(y)=\sum_{l=0}^n 2^{\epsilon l}
          \sum_{i=1}^{2^l}|W(i2^{-l})-W((i-1)2^{-l})|^q .
\]
On the interval of length $h=T2^{-l}$ use \eqref{eq:max}
with that length and translated origin. The Gaussian comparison
moment is $O(2^{-lq/(2r)})$, by \eqref{eq:control} for
the second normalization and projection for the first. Thus
the sum of the weighted comparison moments is bounded. In
passing from the normalization on length $h$ in \eqref{eq:max}
to the one on length $T$, the multiplier is at most
$O(2^{-l/(2r)}\sqrt{1+n})$ before taking powers. Hence the
expectation of the supremum in $y$ of the error for
$\E(A_T(y)\mid\D_y)$ is at most a constant times
\[
 \sum_{l=0}^n 2^{-l(q/(2r)-1-\epsilon)}(1+n)^{q/2}(1+n-l)^{-B}.
\]
This is summable over $n$ if $B>q/2+3$, by splitting at
$l=n/2$.

Almost surely, therefore, $\E(A_T(y)\mid\D_y)$ is eventually
bounded uniformly in the cutoffs. The largest adjacent
increment at level $l$ is at most
$2^{-\epsilon l/q}A_T(y)^{1/q}$. Beyond $n$ the increments
decrease geometrically by linearity. Approximating each
time from below by dyadic points bounds the modulus at
$2^{-m}$ by twice the sum of the largest increments from
level $m$ onwards. This proves tightness, covers the
interpolation at observation points and gives uniform
integrability of each fixed power of the norm by increasing
$q$.

For $T/2\le H\le T$, keep the same $y$. The numerator of
the path at time $s$ is the one for $T$ at $sH/T$.
Take a subsequence on which $H/T$ converges to $c$.
For the first normalization use self-similarity. For the
second, the ratio of the two normalizations tends to
$U_{r,a_rc^{1/r}}(c)^{-1/2}$ for $L_r(T,y)/L_r(H,y)$,
by Theorem~\ref{th:scale}. Rescaling the time interval
by $c$ and dividing by its standard deviation gives the
stated covariance, directly by \eqref{eq:J} or by the
variance ratios. Intersect the events for positive integer
$A$, integer moments and the finitely many levels.
\end{proof}

\section{The last deletions}\label{sec:late}

Fix an exponent $r$, put $\alpha=1/r$, $x=H^\alpha$,
$\rho=\rho_r$, $D=D_r$ from \eqref{eq:scales}, and suppose
$y\ge x$. A prime $p>y$ can remove at most one site. We
give estimates down to bounded $D$, allowing all digits of
depth $k<r$ to be known. The estimates here can also be
applied to this single level with $k=r-1$, even when
$r-1\ge r_0$ in the joint problem.

Write $C_y=\scr_{r,y}\cap(0,H]$ for the candidates.
Conditionally on $\D_y$, let $q_{p,n}$ be the probability of
a hit by $p$ at $n$, ignoring candidacy. If $k\ge1$, then
\[
    q_{p,n}=\ind_{\{n\equiv A_p\bmod p^k\}}p^{k-r}.
\]
At $k=0$ it is $p^{-r}$ in the unrestricted law and
$\ind_{\{p\nmid n\}}/\phi(p^r)$ for the units, where $\phi$
is Euler's totient. These expressions are defined for
all primes, with the probability interpretation using $p>y$.
Let $q_p(I)=\sum_{n\in C_y\cap I}q_{p,n}$.

\begin{lem}\label{lem:rates}
Set $\rho_y=\rho/t_{r,y}$. Fix $B>0$. There is $\delta>0$ such that with probability
$1-O_B(H^{-B})$, simultaneously for all $y\ge x$ and integer
intervals $I,J$ in the window,
\begin{align}
   \sum_{p>y} q_p(I)&=\rho_y |I|\sum_{p>y} p^{-r}
                                      + O(H^{-\delta}),\label{eq:1sum}\\
   \sum_{p>y} q_p(I)q_p(J)&=\rho_y^2 |I||J|\sum_{p>y}p^{-2r}
                                      + O(H^{-\delta}),\label{eq:2sum}\\
   \max_{1\le n\le H}\sum_{p>x}q_{p,n}
                                &\le x^{-7/8},\label{eq:site}\\
   (1-t_{r,y})\#(C_y\cap I)&=(\rho_y-\rho)|I|+O(H^{-\delta}).\label{eq:pred}
\end{align}
The first two estimates hold also with all prime sums restricted
to any fixed finite list of bands $uy<p\le vy$, $1\le u<v$
fixed, and to a fixed residue class of the prime index modulo
a fixed integer.
\end{lem}

\begin{proof}
Let $\epsilon=\alpha/32$. Truncate at $p\le H^M$ with
$M$ sufficiently large in terms of $B$. The expectation
of $\sum_{p>H^M}\sum_{n=1}^H q_{p,n}$ is
$O(H^{1-M(r-1)})$, so we may take this sum at most $H^{-2}$
at the stated probability cost. If $y$ exceeds this
truncation, the deterministic tails are also negligible
and \eqref{eq:pred} follows directly. Otherwise all choices
in the truncated comparisons below occur on polynomially
many index sets.

For $y<p\le H^M$, $0\le l<r$ and any residue $a$, we have
outside an exceptional set of the stated size
\begin{equation}\label{eq:candidates}
 \#\{n\in C_y\cap I:n\equiv a\bmod p^l\}
   =\frac{\rho |I|}{t_{r,y}p^l}
       +O\left(H^\epsilon(1+(H/p^l)^{\alpha/2})\right)
\end{equation}
simultaneously. Under the unrestricted law, on the indices
of the progression we see a sieve with independent uniform
phases up to $y$, by coprimality. Its count multiplied by
$t_{r,y}$ is a projection of the full count at that length.
Apply Jensen, \eqref{eq:base} at sufficiently high even order
and the union bound. The two possible roundings cost $O(1)$.
The case $l=0$ needs no progression and holds for all cutoffs
up to $H^M$. Under the units law use the $O_M(\log H)$
density bound on primes up to $H^M$.

Given the phases up to $y$, let $m_p(I)$ be the mean of
$q_p(I)$ over the lower digits at $p$. It equals
$\#(C_y\cap I)/p^r$ in the unrestricted law. For units
one excludes the multiples of $p$ and divides by $\phi(p^r)$.
In both cases \eqref{eq:candidates} with $l=0,1$ gives
\begin{equation}\label{eq:mrates}
 \sum_{y<p\le H^M}|m_p(I)-\rho_y |I|/p^r|
 \ll H^{\alpha/2+\epsilon}\sum_{p>x}p^{-r}
   \ll H^{-\delta}.
\end{equation}
This comparison uses cancellation of the expected fraction
$1/p$ of multiples in the units model. The case $l=0$
of \eqref{eq:candidates} gives \eqref{eq:pred}.
Retaining $\rho_y$ instead of $\rho$ matters when a power saving is needed.

For $k\ge1$ put $e_p(I)=q_p(I)-m_p(I)$. Given the phases up
to $y$ these are independent centered errors. On the event
\eqref{eq:candidates} for the given $y$, involving only those
phases, all choices of lower digits satisfy
\[
 |e_p(I)|\le a_p=C H^\epsilon p^{k-r}(1+(H/p^k)^{\alpha/2}),
 \qquad
 \sum_{p>x}a_p^2\ll H^{2\epsilon}x^{1-(2-\alpha)(r-k)}.
\]
For the second estimate sum the two powers separately and
use $H^\alpha=x$. The bound saves a power since $k\le r-1$.
Hoeffding's inequality now gives an error $O(H^{-\delta})$
in the sum of the $e_p(I)$, except with probability
$O(\exp(-H^{c_1}))$, taking $\delta,c_1>0$ small enough.
The same holds with the weights $m_p(J)$ bounded by one.
Bound the quadratic errors by $\sum a_p^2$. A union bound
and \eqref{eq:mrates} complete the first two estimates,
also for the restricted sums. At $k=0$ the errors $e_p$
are zero.

For fixed $n$, the variables $q_{p,n}$, $p>x$, are independent,
bounded by $2/x$ and have total mean $O(x^{1-r})\ll 1/x$.
Thus $\E\exp((x/2)\sum_{p>x}q_{p,n})=O(1)$ by convexity
on $[0,1]$ and independence. Take the union over sites
to get \eqref{eq:site}.
\end{proof}

In particular the intensity in \eqref{eq:1sum} and the
predicted deletion count in \eqref{eq:pred} both equal
$D|I|/H+o(1)$ uniformly, since
\begin{equation}\label{eq:squarecost}
  H\left(\sum_{p>x}p^{-r}\right)^2\ll
                  x^{2-r}/(\log x)^2=o(1).
\end{equation}
The same error permits replacement of $\rho_y^2$ by
$\rho^2$ in \eqref{eq:2sum}, using $H/p^r\le1$.
At $r=2$ the bound in \eqref{eq:squarecost} saves only
logarithms.

\begin{prop}\label{prop:late}
At a single level with $y/x\to\infty$ the weak limits and
moment assertions of Theorem~\ref{th:joint}, part 1, hold
uniformly on the data satisfying the bounds in
Lemma~\ref{lem:rates}. This applies for each $0\le k<r$.
\end{prop}

\begin{proof}
Under the conditional law, count hits on $C_y$ with
multiplicity first. These contributions are independent
by prime. Their count on $I$ has covariance with the
count on $J$ equal to
\[
  \sum_{p>y}\{q_p(I\cap J)-q_p(I)q_p(J)\}
      =D\left(\frac{|I\cap J|}H-b_y\frac{|I||J|}{H^2}\right)+o(1),
 \qquad b_y=\rho H\frac{\sum_{p>y}p^{-2r}}{\sum_{p>y}p^{-r}}.
\]
Here $b_y\le \rho H/y^r\to0$.
If $D\to\infty$, each normalized contribution is
$O(D^{-1/2})$. The Lindeberg theorem, or expansion of
the characteristic function with third-order error
$O(D^{-1/2})$ after summation, gives the Brownian
finite-dimensional limits. Indeed the sum of the third
absolute moments before scaling is $O(D)$ for any fixed
linear combination.

For an interval of mean hit count $\lambda$ the centered
moment of even order $q>2$ is $O_q(\lambda+\lambda^{q/2})$.
Expand the moment, excluding single indices and bounding
each factor of order at least two by a constant times the hit
probability. For dyadic levels $l\le\lfloor\log_2 D\rfloor$
use the grid rounded to integer sites. Then
$\lambda\ll D2^{-l}$ by \eqref{eq:1sum}. The normalized
moment is $O_q(2^{-lq/2})$, also with centering by $D$
times the unrounded relative length, since the extra error
is bounded. Summing the dyadic maxima as in
Corollary~\ref{cor:paths} gives tightness down to this
mesh. In the last $O(D)$ cells all oscillations are controlled
by the count in the cell plus a constant, divided by $\sqrt D$.
The $q$th moment of their maximum is $O_q(D^{1-q/2})$.
This proves tightness and bounds all fixed moments of
the uniform norm.

If $D$ is bounded, the sum of the squared probabilities of
a contribution to the whole window is $o(1)$ by
\eqref{eq:2sum} and $b_y\to0$. Thus in the logarithm of
the joint characteristic function for disjoint intervals
only the terms linear in the hit probabilities survive.
By \eqref{eq:1sum} the limiting counts are independent
Poisson with means given by $d_r^*$ times the relative
lengths. Equivalently, the Laplace functionals converge
first on nonnegative step functions and then on nonnegative
continuous functions by uniform approximation and the bounded
expected total. The same moment bound as above gives uniform
integrability of all fixed powers of the total.

\subsect{Counting a site only once}
Let $P$ be the number of pairs of hits on the same candidate.
This bounds the discrepancy for all prefixes. Set
$\lambda=\sum_{p>y}q_p((0,H])$ and $u=x^{-7/8}$.
For positive integers $q$,
\begin{equation}\label{eq:collisions}
       \E(P^q\mid\D_y)\ll_q\sum_{l=1}^q(\lambda u)^l.
\end{equation}
Represent a product of pairs as a graph on the distinct primes.
A connected component of $m\ge2$ vertices requires all of
them to hit a common candidate. Summing the resulting
products of probabilities without the distinction requirement
costs at most
\[
           \sum_{n\in C_y}\left(\sum_{p>y}q_{p,n}\right)^m
                         \le\lambda u^{m-1}
\]
by \eqref{eq:site}. Multiply over components and sum over
the finitely many graph types to get \eqref{eq:collisions}.
When $D\to\infty$, divide by $D^{q/2}$ and use $D\ll x$,
$\lambda=D+o(1)$ and $\sqrt D\,u=o(1)$. For bounded $D$
the discrepancy vanishes in every fixed moment. This gives
the asserted limits for the actual deletions. At a Gaussian
level change the sign for the final count and use
\eqref{eq:pred}, \eqref{eq:squarecost} and $L_r^2\sim D$
to obtain the normalization stated in the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:joint}, part 1]
Corollary~\ref{cor:paths} applies jointly to the levels
with $a_r<\infty$. If any remain, let $s$ be the smallest
remaining exponent. All levels above $s$ have $D_r\to0$,
so their measures converge to zero conditionally, by
Proposition~\ref{prop:late} at depth $k$ and summability
of the exceptional probabilities.

For $s$ apply Proposition~\ref{prop:late} at depth $s-1$.
The paths at smaller levels are measurable given
$\Pcal_y\vee\G_{s-1}$. We spell out why the smaller
conditioning field $\D_y$ can now be used, even for
changing cutoffs. Let $E_H$ be the event that the rate
bounds at depth $s-1$ fail for some $y\ge H^{1/s}$,
so $\pr(E_H)\ll_B H^{-B}$. By Doob's weak maximal inequality
\begin{equation}\label{eq:condfail}
   \pr\left(\sup_y\pr(E_H\mid\D_y)>H^{-B/2}\right)
                                                 \ll_B H^{-B/2}.
\end{equation}
With $B>4$ these probabilities are summable. For each given
$y$ the necessary good conditions at that cutoff are
measurable in the larger field. On them convergence against
a fixed bounded continuous test is uniform along the stated
regime. Thus one may take the expectation of this test
at level $s$ conditionally on the larger field first, and
replace it by its limiting constant, even in the presence
of bounded tests of the preceding levels. Integrating
given $\D_y$ costs $o(1)$ by \eqref{eq:condfail}.
This proves independence and joint convergence. The
individual moment bounds at depth $k$ suffice for the
moment assertion.
\end{proof}

\section{Fourier bounds with a group of primes reserved}\label{sec:fourier}

We prove the smoothing estimate needed for the local law.
We will need it also with an event inserted, in order to prove
tightness when conditioning on an atom. Fix $T=2^n$,
$T/2\le H\le T$ and put
\[
 \eta=\frac1{64R},\qquad \beta=\frac{1-\eta}{R},\qquad
 P_0=\max(y,T^\beta).
\]
For a fixed integer $K\ge2$ divide the primes $p>P_0$ into
$K$ groups by their index in the full sequence of primes
modulo $K$. Call an event $A$ observable if for some one
group it is measurable with respect to $\D_y$ and all phases
outside that group. We reserve the omitted group.
All estimates will hold for each choice of this group.

In the regime of Theorem~\ref{th:joint} write
$\gy_0=\{r:a_r<\infty\}$. Fix $A_0\ge1$ large enough that
$y\le A_0 H^{1/r}$ for all $r\in\gy_0$ under consideration.
There is at most one more Gaussian level $s$, for which
$y/H^{1/s}\to\infty$ and $D_s\to\infty$. We use the estimates
for this level whenever $y\ge H^{1/s}$ and $D_s$ is
sufficiently large. The Poisson levels use the integer
vectors $M_r=(C_{ri}-N_{ri})_i$. Let
\[
   \Phi_A(\xi,\omega)=\E\left[\ind_A
       \exp\left(i\sum_{r\in\gy}\xi_r\cdot(N_r-\widehat N_r)/L_r
                       +i\sum_{r\in\py}\omega_r\cdot M_r\right)
                      \ \middle|\ \D_y\right].
\]
Here $\xi_{ri}\in[-\pi L_r,\pi L_r]$ and
$\omega_{ri}\in[-\pi,\pi]$. If $\gy$ is nonempty put
$M=\|\xi\|_\infty$ and let $(r,i)$ be any coordinate
attaining $M$.

\begin{prop}\label{prop:fourier}
There are constants $c_1,\kappa>0$ such that, except on
an event of probability $O(T^{-\kappa})$, the following
bounds hold simultaneously for the indicated lengths, cutoffs,
intervals, observable events and frequencies.
\begin{align}
 |\Phi_A|&\le\pr(A\mid\D_y)e^{-c_1 M^2}+O(T^{-\kappa})
     && (r\in\gy_0,\ M\le(\log T)^2),\label{eq:med}\\
 |\Phi_A|&\ll_B T^{-B}
     && (r\in\gy_0,\ M>(\log T)^2),\label{eq:high}\\
 |\Phi_A|&\le\pr(A\mid\D_y)e^{-c_1 M^2}
                 +O(e^{-c_1D_s})+O_B(T^{-B})
     && (r=s).\label{eq:last}
\end{align}
In the last two bounds $B$ can be any fixed positive number,
with the exceptional event allowed to depend on $B$.
Constants may depend on $\R,K,A_0$, the numbers of intervals
and the lower bound for their relative lengths.
\end{prop}

We first prove the variance estimate for \eqref{eq:med}.
Here $r\in\gy_0$, $\alpha=1/r$, $X_0=T^\alpha$ and
$D_0=T^{1-\eta}$. These letters will only be used in this
argument. Sieve at level $r$ by $q^r\le D_0$, obtaining the
set $S^0$ and the sigma-field $\F^0$ of those phases.
For a prime in the reserved group with
\begin{equation}\label{eq:band}
             \max(y,X_0^{1-\eta})<p\le C_0X_0
\end{equation}
let $B_p=A_p\bmod p^{r-1}$ and define
\[
    Z_{p,i}=\#\{n\in I_{ri}\cap S^0:n\equiv A_p\bmod p^r\},
    \qquad \Gamma_p=\Cov(Z_p\mid\F^0,B_p).
\]
Take $C_0>4A_0+4$ fixed. The band lies above $P_0$.

\begin{lem}\label{lem:band}
Under either product law, with probability $1-O(T^{-\kappa})$
for some $\kappa>0$, for all these choices,
\begin{equation}\label{eq:matrix}
         \sum_{p\ {\rm in}\ \eqref{eq:band}} \Gamma_p
                   \ \succeq\ c_2 L_r(H,y)^2\,{\rm Id}.
\end{equation}
The sum uses only the reserved group. Here $\succeq$ is
positive semidefinite order and $c_2>0$ is fixed.
\end{lem}

\begin{proof}
We give the quantitative details needed for simultaneous
control as the endpoints and $y$ move. Work first under the
unrestricted law and use all primes in the band before the
restriction $p>y$. For an interval $J$ of $m\le T$ integers
in $(0,T]$ let $Z_p(J)$ denote its hit count on $S^0$. Put
$h=T/p^r$, so $C_0^{-r}\le h<T^\eta$.

\subsect{Fluctuations with the initial phases fixed}
For every shift $v$ the initial two-site count satisfies
\begin{equation}\label{eq:pair}
 \Vu\left(\sum_{n\in J}\ind_{S^0}(n)\ind_{S^0}(n+v)\right)
                         \ll_\nu T^{\alpha+\nu}
\end{equation}
for any $\nu>0$, including $v=0$. This is
\cite[Lemma~4.1]{Local}. Indeed at modulus $q^r$ the local
test excludes at most two classes. Thus a coefficient at
support $d$ is bounded by $2^{\omega(d)}d^{-r}$, where
$\omega(d)$ counts distinct prime divisors. Summing as in
\eqref{eq:energy} bounds the variance by
$\sum_{d>1}4^{\omega(d)}\min(1,T/d^r)\ll_\nu T^{\alpha+\nu}$.

Given $\F^0$, the first moment of $Z_p(J)$ is
$\mu_p=\#(S^0\cap J)/p^r$, and the second moment is
\[
 \mu_p+\frac2{p^r}\sum_{1\le a\le m/p^r}
                \sum_{n,n+ap^r\in J}\ind_{S^0}(n)\ind_{S^0}(n+ap^r).
\]
By \eqref{eq:pair}, and $0\le\mu_p\le h$, the conditional
variance differs from its mean in $L^1$ by
$O_\nu((1+h)^2 T^{-1+\alpha/2+\nu})$, after changing $\nu$
if necessary. Its mean is
\[
     K_r(m/p^r)
       +O_\nu\left((1+h)^2\sum_{q^r>D_0}q^{-r}
                                  +T^{\alpha+\nu}/p^{2r}\right).
\]
Indeed the progression for a fixed phase of $p$ sees the
initial sieve again by coprimality. To pass to the full
sieve on its indices costs the indicated tail by summing
over sites and pairs of sites. The rounding of its length
gives exactly the extra term in \eqref{eq:K}. Subtract
$\Vu\mu_p$ by total variance.

\subsect{The last digit}
Revealing $B_p$ as well decreases the conditional variance
on average over $B_p$. The expected loss is at most
\[
  \Vu\left(\frac1p\#\{n\in J\cap S^0:n\equiv B_p\bmod p^{r-1}\}\right)
     \ll p^{-2}(1+(hp)^\alpha)+(1+h)^2\sum_{q^r>D_0}q^{-r}.
\]
The equality of the expression inside the variance with
the new conditional mean follows by counting the $p$
lifts. For the bound use a progression of step $p^{r-1}$
and the same comparison, now at length at most $1+hp$.
All error bounds just obtained are $O(T^{-20\eta})$ for
$\nu$ sufficiently small. Here $\alpha\ge64\eta$,
$p>X_0^{1-\eta}$ and $\sum_{q^r>D_0}q^{-r}\ll D_0^{\alpha-1}$.

For the variance conditioned on $\F^0,B_p$, we must also
bound fluctuations about its mean over $B_p$.
At fixed initial phases these quantities are independent
over $p$ and bounded by $O((1+h)^2)$. The sum of their
variances is $O(X_0 T^{4\eta})$. Kolmogorov's maximal
inequality on the primes in decreasing order bounds the
probability of a deviation larger than $X_0 T^{-\eta}$,
at any cutoff, by $O(T^{-\alpha+6\eta})$.
For the preceding $L^1$ errors sum absolute values over
all primes of the band and apply Markov's inequality at
the same threshold, at cost $O(T^{-19\eta})$.

\subsect{All endpoints}
Use a grid of step $\lfloor T^{1-3\eta}\rfloor$ on $[0,T]$,
including $0,T$. Taking a union over pairs of its endpoints
costs $O(T^{6\eta})$, leaving a power saving. Moving either
endpoint by one grid step changes the conditional variance
at given $B_p$ by at most
\[
             O((1+h)(hT^{-3\eta}+1/p)).
\]
Indeed the expected number of altered hits is at most the
length divided by $p^r$ plus $1/p$, by counting the sites
in the fiber modulo $p^{r-1}$. Both counts are at most
$1+h$, so compare their squares and squared means. For
$K_r$ the argument changes by at most $hT^{-3\eta}$, and
its slopes up to $h+1$ are $O(1+h)$ by comparing counts
at consecutive lengths. Thus the total new error is
$o(X_0/\log T)$ uniformly.

By polarization we have proved, up to $o(X_0/\log T)$
in each entry, that the matrix sum in \eqref{eq:matrix}
equals the sum of the deterministic matrices formed from
$K_r(m/p^r)$. For disjoint intervals $(a,b]$, $(c,d]$
with $b\le c$, the covariance is half the sum of the
variances on $(a,d]$, $(b,c]$ minus half those on $(a,c]$,
$(b,d]$. This also holds conditionally. All deterministic
matrices are positive semidefinite by the random lattice
interpretation in Section~\ref{sec:variance}.

\subsect{Lower eigenvalue}
For $C_0X_0/2<p\le C_0X_0$ a single hit has probability
bounded below in each interval and a miss has probability
bounded below. Indeed use a lattice of spacing $p^r$ with
the independent sieve on its indices. This gives a smallest
eigenvalue bounded below for each such matrix, hence a
contribution $\gg X_0/\log T$ in the group. For
$p\le X_0/B_0$ and sufficiently large fixed $B_0$, the
smallest eigenvalue is $\gg h^\alpha$ by \eqref{eq:Kfacts}
and the fractional covariance calculation. This approximation
is uniform even for gaps of length $o(T)$, since
$K_r(u)\ll u^\alpha$ at all lengths. The sum of $h^\alpha$
over these primes in \eqref{eq:band} is $X_0$ times
the sum of $1/p$ there. The group receives $1/K$ of the
latter up to $O(X_0^{\eta-1})$ by summing decreasing weights
in consecutive blocks of $K$ primes. Together the two ranges
give $\gg X_0 F(X_0,y)$ by Mertens' theorem as in
\eqref{eq:control}. More explicitly, when $y\le X_0^{1-\eta}$
the reciprocal sum before grouping is bounded below by
a positive constant. Above this cutoff any missing factor
of bounded ratio near $X_0$ costs $O(1/\log T)$, already
covered by the large primes. This proves \eqref{eq:matrix}
by \eqref{eq:control} and $T/2\le H\le T$.

Finally the covariance at a fixed unit $B_p$ is the same
function of its arguments under either product law. The
argument only uses primes up to $C_0X_0$, where the units
law is dominated by $O(\log T)$ times the unrestricted law.
The power saving therefore remains valid.
\end{proof}

\begin{proof}[Proof of \eqref{eq:med}]
Keep the notation of Lemma~\ref{lem:band}.
For $r$ the chosen level, approximate $N_r$ by
\[
       N_r^*=(\#(S^0\cap I_{ri}))_i-\sum_{p^r>D_0} Z_p.
\]
Here $Z_p$ is defined by the same counts also outside the
reserved band. The series is almost surely finite. The
$\ell^1$ error is bounded by the number of pairs of later
hits on the same site in $(0,T]$. Under either law its
expectation is
\[
  \ll T\left(\sum_{p^r>D_0}p^{-r}\right)^2
        \ll T^{1-2(1-\alpha)(1-\eta)} .
\]
By \eqref{eq:control} we divide by at least a constant times
$\sqrt{X_0/\log T}$. Since $1-2(1-\alpha)(1-\eta)<\alpha/2$,
even after multiplication by $(\log T)^2$ there is a power
saving. This majorant covers every $H,y$ in the range.

Reveal all phases outside the reserved band
\eqref{eq:band} and the residues $B_p$ inside. This determines
$A$ and all levels below $r$. For $r<R$ make a further
observation. For each prime of the band, reveal whether it
hits $(0,T]$ modulo $p^{r+1}$ and, if so, its entire phase.
All levels above $r$ are now determined exactly. This includes
coordinates for which an error of one need not be negligible.

Given $B_p$, the probability of a hit in this last test is
at most
\[
                (T/p^{r-1}+1)/p^2\ll T^\eta/p .
\]
For a negative answer the change in the covariance of $Z_p$
is $O(T^{3\eta}/p)$ by total variation and the bound
$|Z_p|\ll T^\eta$. A positive answer costs at most
$O(T^{2\eta})$. The sum of $1/p$ over the entire band before
restriction to $p>y$ is bounded. Thus an upper bound on the
total covariance loss, uniform in all the choices, has expectation
$O(T^{3\eta})$. This uses the number of positive tests in
the entire band, evaluated on the original phases. Markov's
inequality leaves the lower bound \eqref{eq:matrix} with
a smaller constant, except with probability saving a power.
At $r=R$ the extra observation is unnecessary.

Conditional on all the observations, the remaining choices
are independent over primes. Put $\lambda=\xi_r/L_r$.
Then $|\lambda\cdot Z_p|=o(1)$ uniformly in the band, by
$\eta<\alpha/2$. For each remaining independent vector the
square modulus of the conditional characteristic function
is the conditional mean of $\cos(\lambda\cdot(Z_p-Z'_p))$
with $Z'_p$ a conditional independent copy. Subtract from
one and use $1-\cos u\gg u^2$ for small $u$. The product
of the moduli is bounded by $\exp(-c|\xi_r|^2)$ on the
good event by the covariance lower bound. The terms in
$N_r^*$ coming from phases outside the band are already fixed.
The same is true of the predictor and all candidate counts.

To pass to conditioning on $\D_y$, majorize the normalized
error and the exceptional indicators by the nonnegative
bounds on the full dyadic range just obtained. Their expectations
save a power, and the fields of observations contain $\D_y$.
Doob's weak maximal inequality as in \eqref{eq:condfail}
gives the same assertion for their conditional expectations
uniformly in $y$, with smaller powers and outside an event
of probability saving a power. Multiplying by $\ind_A$ before
integration now gives \eqref{eq:med}, since $|\xi_r|\ge M$.
No union over observable events is needed.
\end{proof}

\subsect{Exact choices at large prime powers}
For larger frequencies we keep the actual counts. We give
the common argument for \eqref{eq:high} and \eqref{eq:last}.
It uses pairs of residues as in \cite[Section~5]{Local},
with the additional restriction that the two choices give
the same observations at every other power.

\begin{proof}[Proof of \eqref{eq:high} and \eqref{eq:last}]
First take $r\in\gy_0$. Put $X_0=T^{1/r}$ and keep only
the reserved primes with
\[
                   C X_0<p\le 2C X_0,\qquad C>4A_0+4 .
\]
Their number $m$ is $\asymp X_0/\log T$. Fix the phases
outside these primes. Except with probability $O(e^{-cT})$
at least $c'T$ sites remain in the chosen interval $I_{ri}$.
Indeed the smaller moduli up to $(2C)^r T$ hit at most
\[
            |I_{ri}|\sum_p p^{-r}+O(X_0)
\]
sites, and $\sum_p p^{-r}\le\zeta(2)-1<1$. Beyond that
range the total number of hits with multiplicity on $(0,T]$
is a sum of independent indicators with mean $o(T)$.
Use the exponential moment at one. Both bounds hold for
the units as well. In that law exclude, for each free prime
$p$, the $O(T/p+1)$ sites divisible by $p$ when forming
its pairs.

For each free prime work inside each fiber modulo $p^{r-1}$.
Among its $p$ classes modulo $p^r$, at most $T/p^{r-1}+1$
meet $(0,T]$, fewer than half for large $T$. Match each class
touching a remaining site in $I_{ri}$ to a distinct class
missing the entire window. When $r<R$, among the lifts modulo
$p^R$ above the first class keep only those missing that site
modulo $p^{r+1}$, a fraction $1-1/p$. Pair them injectively
with lifts above the empty class. When $r=R$ use the matched
classes themselves. All unused choices are singletons.
Reveal for each $p$ the pair or singleton containing its
phase. This observation contains the lower digits through
depth $r-1$, hence the required observations in $\D_y$.
Within the pairs the remaining choices are independent
fair coins. The two alternatives coincide at all lower
levels and have no effect at higher levels. They differ
at one site at level $r$.

Before revealing the pairs and singletons, conditionally on
the outside phases, each prime produces a pair with probability
bounded below. Thus there are $\gg m$ pairs except with
probability $O(e^{-c m})$. Label each pair by its site,
and each singleton by its site if it could hit a remaining
candidate at level $r$. For each $p$ the probability of
any one nonempty label is $O(1/T)$. In a fixed order the
conditional probability of repeating an earlier nonempty
label is $O(m/T)$. Thus the probability of at least $\eps m$
repetitions is at most
\[
           2^m(O(m/T))^{\lceil\eps m\rceil}
\]
by choosing the repeating indices. A label used $l\ge2$
times accounts for $l-1$ repetitions and at most $2(l-1)$
indices. Taking $\eps$ small enough leaves $\gg m$ pairs
whose labels occur just once.

Fix all choices outside these pairs. Each retained coin
now changes only the chosen count and changes it by one.
Since $|\xi_{ri}|\le\pi L_r$, the conditional transform is
bounded by
\begin{equation}\label{eq:cos}
 \left|\cos\left(\frac{\xi_{ri}}{2L_r}\right)\right|^{c m}
          \le\exp(-c' m M^2/L_r^2)
          \le\exp(-c''M^2/\log T).
\end{equation}
The total failure probability before conditioning on $\D_y$
is exponentially small in a power of $T$. Take the union over
integer endpoints, maximizing coordinate, level and group,
a polynomial cost. The construction is independent of $y$
in the indicated range, using for instance increasing
order to break ties. Apply the maximal inequality
\eqref{eq:condfail} on the dyadic range. Since
$M>(\log T)^2$ the last expression in \eqref{eq:cos}
is smaller than every fixed inverse power of $T$.
This proves \eqref{eq:high}.

\subsect{The last Gaussian level}
For $r=s$ in \eqref{eq:last} use the reserved group in
$Cy<p\le2Cy$, $C\ge4$. Here $y\ge H^{1/s}$ is larger
than $T^\beta$ for large $T$. First condition on
$\Pcal_y\vee\G_{s-1}$. On the good data of
Lemma~\ref{lem:rates} for this field use $D=D_s$,
$x=H^{1/s}$, $u=x^{-7/8}$. The sum of the hit probabilities
on candidates in the chosen interval from the reserved
band is $\gg D$, by \eqref{eq:1sum} and the prime number
theorem with decreasing weights in groups of $K$. Reveal
all other phases. Except with conditional probability
$O(e^{-cD})$ at most $C_1 D$ candidates are hit by the
other primes above $y$, by the independent exponential
moment bound and \eqref{eq:1sum}. This decreases the sum
of the probabilities in the band by at most
$C_1Du=o(D)$ by \eqref{eq:site}.

Within each already specified fiber use the same matching
as above. The probability of a pair is twice the probability
of hitting a remaining candidate in the chosen interval,
times $1-1/p$ when $s<R$. Thus the number of pairs is
$\gg D$ and the number of nonempty labels is $O(D)$,
except with probability $O(e^{-cD})$, by the upper and
lower exponential bounds for independent indicators.
Only sites still candidates after the outside observations
need labels, including on singletons.

Count repeats until more than $C_2D$ nonempty labels have
appeared, with $C_2$ a sufficiently large constant.
Given previous labels, the probability of a repeat before
stopping is at most $2C_2D/p$, since only one digit remains
up to level $s$. Summing these bounds over the band costs
$O(D/\log y)$ by the prime counting bound. By successive
conditioning the exponential moment at one of the stopped
number of repeats is at most $\exp(O(D/\log y))$.
Hence the probability of $\eps D$ or more repeats is
$O(e^{-c_\eps D})$ for every fixed $\eps>0$. This leaves
$\gg D$ pairs with unique labels outside the same size
of exceptional set. Since $L_s^2\sim D_s$ when
$y/H^{1/s}\to\infty$, the first bound in \eqref{eq:cos}
with $D$ in place of $m$ gives $\exp(-cM^2)$.
In fact $L_s^2\ll D$ on the whole range $y\ge x$ by
\eqref{eq:Epup}.

For any prescribed $B$ take the exceptional probability
in Lemma~\ref{lem:rates} small enough to apply
\eqref{eq:condfail} and a union over $T/2\le H\le T$.
Then its conditional cost given $\D_y$ is $O_B(T^{-B})$
uniformly, outside a set of probability $O(T^{-\kappa})$.
The event $A$ is known before tossing the retained coins.
This gives \eqref{eq:last}, completing Proposition~\ref{prop:fourier}.
\end{proof}

\section{Inversion with Gaussian and Poisson coordinates}\label{sec:inv}

Write $V_*=\prod_{r\in\gy}L_r^{d_r}$ for the volume factor,
$g=\sum_{r\in\gy}d_r$, $p_0=\sum_{r\in\py}d_r$ and
$Q=\prod_{r\in\gy}[-\pi L_r,\pi L_r]^{d_r}$.
All bounds of Proposition~\ref{prop:fourier} hold almost
surely for all sufficiently large dyadic ranges, by summability.
We can intersect the events for integer values of $B,K,A_0$
and reciprocal integer lower bounds on relative lengths.

\begin{cor}\label{cor:dom}
For any observable $A$, almost surely along the stated regimes,
\begin{equation}\label{eq:dom}
  \sup_j V_*\pr(A,N=j\mid\D_y)
                      \le C\pr(A\mid\D_y)+o(1).
\end{equation}
The error is uniform over the observable events.
The constant can be chosen deterministically on the good
events of Proposition~\ref{prop:fourier}.
\end{cor}

\begin{proof}
Use Fourier inversion and take absolute values. The Poisson
cube has fixed volume. In \eqref{eq:med} the error is
integrated over a cube of polylogarithmic side and the
first term is integrable on the whole space. The total
volume of $Q$ is at most polynomial in $T$, so the error
in \eqref{eq:high} is negligible for $B$ large.
For \eqref{eq:last}, the integration domain where a
coordinate of level $s$ is maximal is contained in
$[-\pi L_s,\pi L_s]^g$. Thus even the $e^{-c_1D_s}$
error costs at most $O(D_s^{g/2}e^{-c_1D_s})=o(1)$.
It is important here that $D_s\to\infty$ can be arbitrarily
slow. When $g=0$ the bound is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:joint}, part 2]
With $A$ the whole space, denote the transform by $\Phi$.
The scaled difference on the left in \eqref{eq:joint}
before subtraction is
\begin{align*}
  \frac1{(2\pi)^{g+p_0}}\int_{Q\times[-\pi,\pi]^{p_0}}
     & e^{-i\xi\cdot z-i\omega\cdot m}\Phi(\xi,\omega)\\[-2pt]
     &{}\times\prod_{\substack{r\in\gy\\1\le i\le d_r}}
       \big\{L_r(e^{-i\xi_{ri}/L_r}-1)\big\}^{\ell_{ri}}
                                    \dd\xi\dd\omega .
\end{align*}
The coordinates $m$ here refer to the numbers of deletions.
The sign in their phase follows from
$N_{ri}=j_{ri}$ if and only if $M_{ri}=C_{ri}-j_{ri}$.
The multiplier is bounded by $(1+|\xi|)^{|\ell|}$.
All the integrated errors in the proof of
Corollary~\ref{cor:dom} still vanish with this weight,
taking $B$ large enough. In the region for \eqref{eq:last}
the extra factor costs at most $O(1+D_s^{|\ell|/2})$.
The remaining tails are bounded by an integrable Gaussian
times the same polynomial.

On every fixed compact set in $\xi$, the transform converges
pointwise by part 1, since the continuous limits have continuous
paths and no limiting point process has points on the fixed
limiting boundaries with positive probability. The multiplier
converges to $\prod_{r,i}(-i\xi_{ri})^{\ell_{ri}}$. Bounded
convergence and the tail bounds give convergence in $L^1$
of the product excluding the phase. The phase has modulus
one for all choices of $j$. Inverting the Gaussian derivatives
and Poisson characteristic functions separately proves
\eqref{eq:joint}.
\end{proof}

\section{Fixing the counts}\label{sec:bridges}

A local limit theorem gives the correct density at the
conditioning vector. To control a path there, dividing a
bound on an ordinary bad event by the conditioning probability
could cost a factor $V_*$. We avoid this loss by decomposing
the path, extending the two-group argument in
\cite[Section~7]{Local}. The number of groups is allowed to depend on all
the orders and numbers of intervals. This lets one use a
common initial cutoff even for widely separated exponents.

\begin{proof}[Proof of Theorem~\ref{th:joint}, part 3]
Take a sequence as in part 3. By \eqref{eq:joint},
$V_*\pr(N=j\mid\D_y)$ tends to a positive number. We work
on the common event of probability one used for parts 1
and 2 and for \eqref{eq:dom}. Choose $K\ge2$ so large that
\[
       K\beta(r_0-1)>3+\sum_{r\in\R}d_r/(2r).
\]
Use the groups from Section~\ref{sec:fourier}. For
$J\subseteq\{1,\ldots,K\}$ write $\F_J$ for the sigma-field
generated by $\D_y$, the primes up to $P_0$ and the phases
of the groups indexed by $J$. For $r\in\gy$ write
$W_r^J=\E(W_r\mid\F_J)$, taking expectations on the grid
and interpolating. The projection for the full set of groups
is $W_r$ itself.

\subsect{The interaction of all groups}
Consider
\[
        R_r=\sum_{J\subseteq\{1,\ldots,K\}}
                        (-1)^{K-|J|}W_r^J.
\]
The predictor cancels. In the unnormalized count, the
contribution to the alternating sum from a site surviving
the initial sieve is the product over groups of their
survival indicators at the site, each centered by its
conditional mean given $\D_y$. Indeed the groups are
independent given $\D_y$ and the initial phases. Expanding
the product gives exactly the projections with the
displayed signs.

We need a common bound over $y$. Let $U_{gi}(n')$ denote
the indicator that a prime above $T^\beta$ in group $g$
\emph{before} imposing $p>y$ hits the site $n'$ at level
$i$. The corresponding centered factor for level $r$ is
bounded in absolute value by
$U_{gr}(n')+\E(U_{gr}(n')\mid\G_k)$. Indeed the actual
group uses a subset of these primes, and its hit probability
given the data depends only on their lower digits. Hence
for $L_r\ge1$,
\[
 \|R_r\|_\infty\le
       \sum_{n'=1}^T\prod_{g=1}^K
         \big(U_{gr}(n')+\E(U_{gr}(n')\mid\G_k)\big).
\]
The expectation of the bound is at most
\[
           T\left(4\sum_{p>T^\beta}p^{-r}\right)^K
                              \ll T^{1-K\beta(r-1)}
\]
by independence of disjoint groups, including their lower
digits. Since $V_*\ll T^{\sum_r d_r/(2r)}$, the expectation
of this majorant times the latter deterministic upper
bound for $V_*$ is $O(T^{-2})$. Apply the conditional maximal
inequality \eqref{eq:condfail} to that nonnegative variable
at threshold $T^{-1/2}$. Summability on dyadic $T$ gives
$V_*\E(\|R_r\|_\infty\mid\D_y)=o(1)$ almost surely.
Consequently $R_r$ tends to zero in conditional probability
even given $N=j$.

\subsect{Proper projections}
Let $\omega(f,\delta)$ be the uniform modulus of continuity
at distance $\delta$. For proper $J$ the event
$A=\{\omega(W_r^J,\delta)>\eps\}$ is observable.
By \eqref{eq:dom}, Markov and conditional Jensen,
\[
 \pr(A\mid\D_y,N=j)
       \le C\pr(A\mid\D_y)+o(1)
       \le C\eps^{-1}\E(\omega(W_r,\delta)\mid\D_y)+o(1).
\]
By part 1 the last expectation has upper limit tending to
zero as $\delta\downarrow0$, using uniform integrability
of the norms. All projections start at zero. This gives
tightness of every proper projection and hence of $W_r$
under the prescribed lattice counts.

\subsect{Point measures}
If $r\in\py$, eventually $y>H^{1/r}$ and $y>T^\beta$.
For any interval $J'$ in the window, a deletion of a
candidate there is witnessed by a hit in one of the groups.
Each such event is observable using just that group and
the data. By \eqref{eq:1sum} the sum of their conditional
probabilities is at most $D_r|J'|/H+o(1)$. Hence by
\eqref{eq:dom} the probability of any such deletion given
also $N=j$ is $O(|J'|/H)+o(1)$. In particular, gaps of
vanishing relative length can be discarded, and no points
can concentrate at a deterministic boundary. This estimate
alone does not bound multiplicities. Tightness of the total
number of points will follow from the same refinement
as the finite-dimensional limits.

\subsect{Refining the intervals}
At each level refine its given intervals and the gaps between
and outside them by cutting at finitely many fixed times
away from the limiting endpoints. Round down on the grid.
Retain all pieces of positive limiting relative length.
Every original prescribed interval is the union of its
retained pieces for large $H$. The omitted gaps have negligible
increments for Gaussian levels by tightness and negligible
point counts by the preceding paragraph.

Apply part 2 to the retained pieces, at order zero. At each
Gaussian level replace the last subcount of each prescribed
interval by the original total. This is an integer change
of variables of determinant of absolute value one. Since
the predictor is additive, the same linear transformation
holds on the centered coordinates. At a Poisson level use
deletion counts and replace a last count by the total
in the same way. Divide the resulting mass by $p_y(j)$.
If $l_r$ Gaussian coordinates remain free at a given level,
their mesh is $1/L_r$ in each direction. The local error in
the ratio is uniformly $o(\prod_{r\in\gy}L_r^{-l_r})$.
Riemann sums over compact sets of free Gaussian coordinates,
together with sums over finite sets of free integer deletion
counts, therefore converge to those for the product limits
conditioned on the indicated totals. The translates of the
meshes are immaterial. This remains true if there are no
free coordinates of one or both types.

The limiting conditional law has mass one, since the
Gaussian density and the Poisson masses used in the denominator
are their respective marginals. Thus no mass escapes.
Taking also the exterior pieces gives tightness of the
total number of points at each Poisson level. This suffices
for tightness of finite point measures on $[0,1]$.
Observation on a dense set of times with no limiting boundary
atoms identifies all the joint limits. Gaussian regression
gives \eqref{eq:bridge}. The Poisson description follows
from the multinomial law of subcounts at fixed total.
\end{proof}

\section{Entropy and rounded predictions}\label{sec:information}

We prove Theorem~\ref{th:entropy}. We first compute the
information in all the observations. To tell how much survives
rounding, we must then address a possible loss of one bit at a
late cutoff. Two consecutive candidate counts may give the
same rounded prediction.

\subsect{One formula across the two types of limits}
Use the notation of \eqref{eq:F}. Along the regimes of
Theorem~\ref{th:joint}, $\Lambda_r(H,y)\to\Lambda_r$ by
Section~\ref{sec:variance}. Its eigenvalues and their
reciprocals are bounded. The function $\Ent(\Po(\lambda))$
is continuous on $[0,\infty)$ by locally uniform summability,
and is $\tfrac12\log(2\pi e\lambda)+o(1)$ as
$\lambda\to\infty$. For the latter, take a Poisson variable
$Z$ of mean $\lambda$ and apply Stirling's formula to
$\lambda-Z\log\lambda+\log Z!$ on $|Z-\lambda|\le\lambda/2$.
Taylor expansion there gives the half logarithm of
$2\pi\lambda$ plus $(Z-\lambda)^2/(2\lambda)$ with expected
absolute error $O(\lambda^{-1/2})$, using the second and
fourth moments. The complement costs exponentially little by
the exponential moment bound and Cauchy--Schwarz.

When $L_r\to\infty$ this proves $F_r=e_r+o(1)$. For bounded
$L_r$ necessarily $y/\xx\to\infty$ and $L_r^2\sim D_r$
by the proof of Theorem~\ref{th:scale}, even if $D_r\to0$.
Now the limiting covariance is diagonal with the relative
lengths on its diagonal. This proves the same assertion.
In particular
\begin{equation}\label{eq:uniformF}
       F_r=d_r\log b_r+O(1),\qquad b_r=\max(1,L_r).
\end{equation}

\subsect{The entropy of a conditional law}
Fix a single exponent $r$, write $b=b_r$, $d=d_r$,
and allow any depth $k<r$. Let $p(j)$ denote the conditional
mass at $j\in\mathbb Z^d$ at this level, with the cutoff $y$
understood. We claim that almost surely,
\begin{equation}\label{eq:randomH}
  \sup_{y\ge1}\left|-\sum_j p(j)\log p(j)-F_r(H,y)\right|\to0,
\end{equation}
and that the convergence holds in $L^1$ as well.

To see the first assertion, take subsequences as in
Theorem~\ref{th:joint}, also extracting limiting endpoints.
At a Gaussian level write $z_j=(j-\widehat N_r)/b$ and
$t_j=b^d p(j)$. The entropy less $d\log b$ is
$-b^{-d}\sum_j t_j\log t_j$. On any fixed box in $z$ these
are Riemann sums for the entropy integral of the limiting
density, by the local theorem and continuity at zero with
$0\log0=0$. This holds for any translates of the grid.
For the tails use
\[
       -C t_j\le -t_j\log t_j\le
                         |z_j|^2 t_j+\exp(-1-|z_j|^2).
\]
The lower bound uses $\sup_j t_j=O(1)$. The upper bound
holds for all $t_j\ge0$ by maximization. The fourth moments
of $z_j$ under $p$ stay bounded by part 1 of the theorem.
The Gaussian tail sum times $b^{-d}$ is uniformly small
outside large boxes by comparison with integrals over the
grid cells. This proves the desired convergence. At a
Poisson level take $t_j=p(j)$, using deletion counts as
coordinates in place of $z_j$. The same truncation argument
on this integer grid gives the Poisson entropies. This
proves \eqref{eq:randomH} by the subsequence criterion.

\subsect{Taking expectations at a chosen cutoff}
The lower bound on the entropy less $d\log b$ is $-O(1)$
uniformly in $y$ outside an event of probability
$O(H^{-\kappa})$. Indeed, $\sup_j b^d p(j)=O(1)$ there.
For $y\le\xx$ use the proof of Corollary~\ref{cor:dom}
with $A_0=1$ at this one level. For $y\ge\xx$ and $D_r$
sufficiently large use \eqref{eq:last}, with $L_r^2\ll D_r$
in the volume bound. When $b$ is bounded the estimate is
immediate. On the exceptional event the lower bound
$-d\log b$, of absolute value $O(\log(2H))$, costs $o(1)$
in expectation.

For an upper bound use the preceding exponential inequality
with $z_j=(j-\widehat N_r)/b$ throughout. We have
\begin{equation}\label{eq:ufour}
       \E\left(\sup_y\sum_j p(j)|z_j|^4\right)=O(1).
\end{equation}
Up to $\xx$ use Proposition~\ref{prop:max} with $h=H$.
The error can absorb $(\sigma_r/b)^4\ll(\log H)^2$,
and the comparison fourth moment in this normalization
is bounded by \eqref{eq:control}. For $y\ge\xx$ we have
$L_r^2\asymp D_r$ uniformly, by the variance equivalents
and subsequences. On the good data of Lemma~\ref{lem:rates},
the fourth moment bounds of Proposition~\ref{prop:late}
use only $D_r\ll\xx$ and the comparison of the scales,
so apply over this whole range. In detail, the centered
fourth moment of the hit count is $O(1+D_r^2)$,
\eqref{eq:collisions} gives the same upper bound for
the fourth moment of the error, and the change of center
is $o(1)$ by \eqref{eq:squarecost}. On the exceptional
event use $O(H^4)$ with $B>5$.
This proves \eqref{eq:ufour}. Jensen's inequality now
bounds the positive part of the centered entropy in $L^2$,
even after taking the supremum. Together with
\eqref{eq:uniformF} and the lower bound this proves the
$L^1$ assertion in \eqref{eq:randomH}.

At a stopping time the conditional mass is the kernel
evaluated at the observed cutoff. We may therefore take
expectations to get \eqref{eq:allstop} at one level.
For the joint entropy apply the chain rule in increasing
order of $r$. Each term is at most the entropy at that level
given $\D_\tau$. It is at least the entropy given the stopped
field for $\Pcal_y\vee\G_{r-1}$, since that field contains
all the preceding counts and $\D_\tau$, and $\tau$ remains
a stopping time. Both bounds are $\E F_r(H,\tau)+o(1)$.
This proves \eqref{eq:allstop}. Taking $k=0$ and $y=1$
gives the unconditional entropy. In the range of
\eqref{eq:stop} the Gaussian scales satisfy
$L_r^2\sim\sigma_r^2 w_r(\log y/\log H)$ uniformly, and
the limiting covariance matrices are $\Sigma_r$.
Subtraction proves \eqref{eq:stop}.

\subsect{When two candidate counts round to the same integer}
Write $T_\tau=(\tau,[\widehat N(\tau)])$. Fix $A>1$.
Form $T_\tau^+$ by adjoining the candidate counts at levels
with $L_r(H,\tau)\le A$. We show that
\begin{equation}\label{eq:alias}
                  \Ent(T_\tau^+\mid T_\tau)=o(1).
\end{equation}

Consider one interval of length $h$ at a level $r$.
Write $C(y)$ for its candidate count and $N'$ for its
final count. On the range $L_r(H,y)\le A$, we have
$D_r\ll_A1$ and $\delta_y=1-t_{r,y}\ll_A 1/H$. With
probability arbitrarily close to one, for $M$ fixed large
enough and $H$ sufficiently large,
\begin{equation}\label{eq:concentration}
  0\le C(y)-N'\le M,\qquad |N'-\rho_r h|\le M\sigma_r
\end{equation}
simultaneously over this range. Indeed the first difference
decreases in $y$, and at the earliest allowed cutoff its
mean is bounded by summing hit probabilities, at most
$2h\sum_{p>y}p^{-r}$. For the second assertion use
Proposition~\ref{prop:max} at $y=1$, $k=0$.

For large $H$ at most two integers in $[0,h]$ give the same
rounded value under multiplication by $1-\delta_y$.
If two do, they are consecutive, say $n,n+1$, and some
positive half-integer $m+1/2$ lies between $\delta_y n$
and $\delta_y(n+1)$. In particular $m=O_A(1)$ and
$\delta_y\ge 1/(2H)$. The candidate count in question is at
distance at most one from
\[
                    z_m(y)=\frac{m+1/2}{\delta_y}.
\]
The lower bound on $\delta_y$ implies
$y\ll_r(H/\log H)^{1/(r-1)}$ by the prime number theorem.
At the prime $p$ the decrease in $\delta$ is exactly
$t_{r,p}/p^r$. Thus, for fixed $m$, any two distinct
values of $z_m(y)$ relevant to an ambiguity are separated by
at least
\begin{equation}\label{eq:separation}
 c_A H^2(\log H/H)^{r/(r-1)}
   =c_A H^{(r-2)/(r-1)}(\log H)^{r/(r-1)}=:s_H\longrightarrow\infty .
\end{equation}
For $r=2$ the logarithmic factor alone gives this divergence.

By \eqref{eq:concentration}, an ambiguity at \emph{any} such
cutoff restricts $N'$ to a deterministic set of
$O_{A,M}(1+\sigma_r/s_H)$ integers, apart from the exceptional
probability in \eqref{eq:concentration}. Each integer has
probability $O(1/\sigma_r)$ by Theorem~\ref{th:joint} at
$y=1$, $k=0$. Let $H$ and then $M$ tend to infinity. The
probability of ambiguity at the chosen cutoff is $o(1)$.
Whether there is more than one preimage in $[0,h]$ is known
from $T_\tau$ itself. The cost is at most $\log 2$ per
ambiguous coordinate, proving \eqref{eq:alias}.

\subsect{Retaining the information}
We bound $\Ent(N\mid T_\tau^+)$ from above using probability
masses depending only on $T_\tau^+$. For such a mass $q$
the bound is $\E[-\log q(N)]$, by nonnegativity of relative
entropy \cite[Chapter~2]{CT}. Use a product over levels.
For its evaluation we can first condition on all of $\D_\tau$.

If $L_r>A$, take on $\mathbb Z^{d_r}$ the probabilities
proportional to
\[
  \exp\left(-\tfrac12 u^\top\Lambda^{-1}u\right),\qquad
       u=(j-[\widehat N_r])/L_r,\qquad
       \Lambda=\Lambda_r(H,\tau).
\]
The log of the normalizing sum is
$d_r\log L_r+\tfrac12\log((2\pi)^{d_r}\det\Lambda)+o(1)$
as $L_r\to\infty$, by Riemann summation uniformly for the
allowed matrices. The expected quadratic cost including
the half, conditionally on the data, tends to $d_r/2$
almost surely along every sequence with $L_r\to\infty$,
by Theorem~\ref{th:joint}, part 1, and the bounded rounding
error. Consequently the expected excess over $F_r$ on
$L_r>A$ tends to zero as $H$ and then $A$ tend to infinity.
More precisely, almost surely the limsup in $H$ of the
supremum over these cutoffs of the absolute conditional
error tends to zero with $A$, by subsequences. The uniform
$L^2$ bound from \eqref{eq:ufour} justifies taking expectations
by truncation.

If $L_r\le A$, take the distribution of the candidates less
independent Poisson variables with means
$\max(\eps,D_r h_{ri}/H)$, for fixed $\eps>0$. The negative
log probability on nonnegative deletions is bounded by
a constant depending on $A,\eps$ times one plus the sum of
the squared deletions. The uniform bounds of
\eqref{eq:ufour} apply here too, since
$(1-t_{r,y})H\ll_A1$. Along any sequence with limiting
parameters, part 1 of the theorem therefore gives convergence
of the conditional expected cost to that for the limiting
Poisson laws. For a single coordinate the excess over its
limiting entropy is
\[
       \lambda\log(\lambda/\lambda')+\lambda'-\lambda\le\eps,
         \qquad \lambda'=\max(\eps,\lambda)
\]
with the continuous convention at zero. As before,
subsequences and uniform integrability bound the mean excess
on this range by $d_r\eps+o(1)$ at fixed $A,\eps$.

Finally $\Ent(N\mid T_\tau)\le\Ent(N\mid T_\tau^+)
+\Ent(T_\tau^+\mid T_\tau)$. Subtract \eqref{eq:allstop},
use \eqref{eq:alias}, and let $\eps$ decrease to zero and
$A$ increase to infinity after the limit in $H$. This gives
\eqref{eq:suff} and completes the proof of Theorem~\ref{th:entropy}.

\section{Guessing the count under a budget}\label{sec:decision}

Suppose we can choose how far to read, with a constraint
on the average cost. We win if our prediction is exactly
right. Could a particularly informative sequence of early
observations tell us when to stop? In the limit we will
need only a choice between two predetermined cutoffs.
The two suffice even when the competing strategies can
use all the data seen so far.

Take $\R=\{r\}$, observing phases modulo $p^r$. Use the whole interval, and write
$N=S_r(H)$. Either product law is allowed, with $0\le k<r$.
Set
\begin{equation}\label{eq:cost}
 q=r-1,\qquad B_H=(\rho_r H/\log H)^{1/q},\qquad
 p_m(\lambda)=e^{-\lambda}\lambda^m/m!\quad (m=0,1,\ldots).
\end{equation}
Define $f(0)=0$, $f(u)=\max_m p_m(u^{-q})$ for $u>0$.
Write $\bar f$ for its least concave majorant on $[0,\infty)$.

\begin{thm}\label{th:budget}
Fix $b>0$. Among all stopping times $\tau$ of
Theorem~\ref{th:entropy} with $\E\tau\le b B_H$ and all
integer guesses measurable in $\D_\tau$, the supremum of
the probability of success tends to $\bar f(b)$. With
a deterministic cutoff it tends to $f(b)$. A deterministic upper bound $\tau\le b B_H$
also gives $f(b)$ since all earlier observations are
available at that last cutoff. The mean-budget limits
are unchanged if the budget constraint is instead
\begin{equation}\label{eq:costnats}
 \Ent\big((\tau,(A_p)_{p\le\tau})\mid\G_k\big)\le(r-k)b B_H .
\end{equation}
The optimal limiting value can be attained using at most
two cutoffs, choosing between them from an initial
observation of cost $o(B_H)$.
\begin{enumerate}
\item For $r\ge3$, put $b_*=q^{1/q}$. Then
\[
  \bar f(b)=
      \begin{cases}
        (b/b_*)e^{-1/q},&0\le b\le b_*,\\
        e^{-b^{-q}},& b\ge b_* .
      \end{cases}
\]
The gain over a single cutoff is strict for $0<b<b_*$.
\item For $r=2$ the branch $m$ of $f$ is $p_m(1/b)$ on
$m\le1/b\le m+1$. Replace each junction of adjacent branches
by their common tangent segment. These segments are disjoint,
and part of every branch remains. This gives $\bar f$,
strictly above $f$ in the interior of each replaced interval.
In particular,
\begin{equation}\label{eq:numeric}
                    0.4066921<\bar f(1)<0.4066922 .
\end{equation}
\end{enumerate}
\end{thm}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=10.6cm,y=20cm,font=\footnotesize,line cap=round,line join=round]
\definecolor{rust}{HTML}{AD4810}
\begin{scope}[shift={(-.64,-.30)}]
\foreach \y in {.32,.36,.40,.44,.48,.52}{
 \node[left] at (.64,\y) {$0\y$};
 \draw[black!17,thin] (.64,\y)--(1.75,\y);
}
\foreach \x in {0.7,0.8,0.9,1,1.1,1.2,1.3,1.4,1.5,1.6,1.7}{
 \draw[black!35,thin] (\x,.30)--(\x,.296);
 \node[below] at (\x,.296) {$\x$};
}
\draw[black!45,thin] (1.75,.30)--(.64,.30)--(.64,.565);
\node[anchor=west] at (.64,.58) {Limiting probability of an exact prediction};
\node[right] at (1.75,.30) {$b$};
\draw[ink,line width=1.05pt] plot coordinates {
(0.6400,0.32751779) (0.6450,0.32893911) (0.6500,0.33032488) (0.6550,0.33167573) (0.6600,0.33299225)
(0.6650,0.33427504) (0.6700,0.33552469) (0.6750,0.33674177) (0.6800,0.33792687) (0.6850,0.33908056)
(0.6900,0.34020337) (0.6950,0.34129588) (0.7000,0.34235862) (0.7050,0.34339213) (0.7100,0.34439694)
(0.7150,0.34537356) (0.7200,0.34632251) (0.7250,0.34724430) (0.7300,0.34813941) (0.7350,0.34900835)
(0.7400,0.34985158) (0.7450,0.35066960) (0.7500,0.35146285) (0.7550,0.35223181) (0.7600,0.35297691)
(0.7650,0.35369862) (0.7700,0.35439735) (0.7750,0.35507355) (0.7800,0.35572763) (0.7850,0.35636001)
(0.7900,0.35697110) (0.7950,0.35756130) (0.8000,0.35813100) (0.8050,0.35868058) (0.8100,0.35921044)
(0.8150,0.35972095) (0.8200,0.36021246) (0.8250,0.36068535) (0.8300,0.36113996) (0.8350,0.36157665)
(0.8400,0.36199575) (0.8450,0.36239761) (0.8500,0.36278255) (0.8550,0.36315090) (0.8600,0.36350297)
(0.8650,0.36383908) (0.8700,0.36415954) (0.8750,0.36446464) (0.8800,0.36475468) (0.8850,0.36502995)
(0.8900,0.36529074) (0.8950,0.36553733) (0.9000,0.36576999) (0.9050,0.36598899) (0.9100,0.36619459)
(0.9150,0.36638706) (0.9200,0.36656665) (0.9250,0.36673361) (0.9300,0.36688819) (0.9350,0.36703063)
(0.9400,0.36716117) (0.9450,0.36728003) (0.9500,0.36738744) (0.9550,0.36748364) (0.9600,0.36756883)
(0.9650,0.36764325) (0.9700,0.36770708) (0.9750,0.36776056) (0.9800,0.36780387) (0.9850,0.36783722)
(0.9900,0.36786080) (0.9950,0.36787481) (1.0000,0.36787944) (1.0050,0.36971425) (1.0100,0.37153990)
(1.0150,0.37335645) (1.0200,0.37516395) (1.0250,0.37696243) (1.0300,0.37875195) (1.0350,0.38053254)
(1.0400,0.38230427) (1.0450,0.38406718) (1.0500,0.38582131) (1.0550,0.38756671) (1.0600,0.38930343)
(1.0650,0.39103151) (1.0700,0.39275101) (1.0750,0.39446196) (1.0800,0.39616443) (1.0850,0.39785845)
(1.0900,0.39954408) (1.0950,0.40122135) (1.1000,0.40289032) (1.1050,0.40455104) (1.1100,0.40620355)
(1.1150,0.40784789) (1.1200,0.40948413) (1.1250,0.41111229) (1.1300,0.41273244) (1.1350,0.41434461)
(1.1400,0.41594885) (1.1450,0.41754521) (1.1500,0.41913374) (1.1550,0.42071448) (1.1600,0.42228748)
(1.1650,0.42385278) (1.1700,0.42541043) (1.1750,0.42696048) (1.1800,0.42850296) (1.1850,0.43003793)
(1.1900,0.43156544) (1.1950,0.43308551) (1.2000,0.43459821) (1.2050,0.43610357) (1.2100,0.43760164)
(1.2150,0.43909246) (1.2200,0.44057608) (1.2250,0.44205254) (1.2300,0.44352189) (1.2350,0.44498416)
(1.2400,0.44643940) (1.2450,0.44788765) (1.2500,0.44932896) (1.2550,0.45076337) (1.2600,0.45219092)
(1.2650,0.45361165) (1.2700,0.45502561) (1.2750,0.45643283) (1.2800,0.45783336) (1.2850,0.45922724)
(1.2900,0.46061451) (1.2950,0.46199520) (1.3000,0.46336937) (1.3050,0.46473705) (1.3100,0.46609827)
(1.3150,0.46745309) (1.3200,0.46880154) (1.3250,0.47014366) (1.3300,0.47147948) (1.3350,0.47280905)
(1.3400,0.47413241) (1.3450,0.47544959) (1.3500,0.47676063) (1.3550,0.47806557) (1.3600,0.47936445)
(1.3650,0.48065730) (1.3700,0.48194417) (1.3750,0.48322508) (1.3800,0.48450008) (1.3850,0.48576920)
(1.3900,0.48703248) (1.3950,0.48828996) (1.4000,0.48954166) (1.4050,0.49078763) (1.4100,0.49202790)
(1.4150,0.49326251) (1.4200,0.49449148) (1.4250,0.49571487) (1.4300,0.49693269) (1.4350,0.49814498)
(1.4400,0.49935179) (1.4450,0.50055313) (1.4500,0.50174906) (1.4550,0.50293959) (1.4600,0.50412476)
(1.4650,0.50530460) (1.4700,0.50647916) (1.4750,0.50764845) (1.4800,0.50881251) (1.4850,0.50997138)
(1.4900,0.51112508) (1.4950,0.51227365) (1.5000,0.51341712) (1.5050,0.51455552) (1.5100,0.51568887)
(1.5150,0.51681722) (1.5200,0.51794059) (1.5250,0.51905901) (1.5300,0.52017251) (1.5350,0.52128112)
(1.5400,0.52238488) (1.5450,0.52348380) (1.5500,0.52457793) (1.5550,0.52566728) (1.5600,0.52675189)
(1.5650,0.52783178) (1.5700,0.52890700) (1.5750,0.52997755) (1.5800,0.53104347) (1.5850,0.53210479)
(1.5900,0.53316154) (1.5950,0.53421375) (1.6000,0.53526143) (1.6050,0.53630462) (1.6100,0.53734335)
(1.6150,0.53837763) (1.6200,0.53940751) (1.6250,0.54043300) (1.6300,0.54145413) (1.6350,0.54247092)
(1.6400,0.54348341) (1.6450,0.54449162) (1.6500,0.54549556) (1.6550,0.54649528) (1.6600,0.54749079)
(1.6650,0.54848212) (1.6700,0.54946929) (1.6750,0.55045233) (1.6800,0.55143126) (1.6850,0.55240610)
(1.6900,0.55337689) (1.6950,0.55434364) (1.7000,0.55530637) (1.7050,0.55626512) (1.7100,0.55721990)
(1.7150,0.55817074) (1.7200,0.55911766) (1.7250,0.56006068) (1.7300,0.56099983) (1.7350,0.56193512)
(1.7400,0.56286659) (1.7450,0.56379425) (1.7500,0.56471812)
};
\draw[rust,dashed,line width=1.15pt] (0.69592096,0.34149385)--(1.57087670,0.52909504);
\fill[rust] (0.69592096,0.34149385) circle[radius=1.8pt];
\fill[rust] (1.57087670,0.52909504) circle[radius=1.8pt];
\draw[black!45,densely dotted] (1,.30)--(1,.4066921);
\fill[ink] (1,.3678794) circle[radius=2pt];
\fill[rust] (1,.4066921) circle[radius=2pt];
\node[ink,below right=2pt] at (1,.3678794) {$1/e$};
\node[rust,above left=1pt] at (1,.4066921) {$0.40669\ldots$};
\draw[ink,line width=1pt] (.685,.536)--(.765,.536);
\node[anchor=west] at (.772,.536) {Fixed cutoff};
\draw[rust,dashed,line width=1.15pt] (.685,.512)--(.765,.512);
\node[anchor=west] at (.772,.512) {Two cutoffs at the same mean cost};
\end{scope}
\end{tikzpicture}
\caption{Squarefree integers near the last change of mode.
The dashed line joins two points of tangency. Between them
one can improve on a fixed cutoff by mixing those two
observations. The horizontal axis measures the budget in
units of $B_H$.}\label{fig:budget}
\end{figure}

\begin{proof}
\subsect{An upper bound for any strategy}
By Theorem~\ref{th:joint}, almost surely,
\[
       \sup_{y\ge1}\left|\max_j\pr(N=j\mid\D_y)
                                     -f(y/B_H)\right|\to0 .
\]
Indeed when $y/B_H\to u\in(0,\infty)$ we have $D_r\to u^{-q}$
by \eqref{eq:D}. Apply the local result to the deletions.
When $u=\infty$ there are no further deletions with
probability tending to one. When $u=0$ every subsequence
has a further subsequence in a Gaussian regime with
$L_r\to\infty$, giving a vanishing maximum. Here $f$ is
continuous and increasing, since a mode at mean $\lambda$
is $\lfloor\lambda\rfloor$, and $f(u)\to0$ at zero by
Stirling's formula.

At a stopping time the best guess is a mode of the conditional
distribution. Bounded convergence and Jensen's inequality
therefore give an upper bound $\E f(\tau/B_H)+o(1)
\le\bar f(b)+o(1)$ under the mean constraint, using
monotonicity of $\bar f$ from the formulas below.

Given the lower digits, any possible stopped transcript has
probability equal to the product of the reciprocals of
the numbers of available choices at its successive primes.
Indeed the decision to stop there is determined by that
prefix and the lower digits. Its negative log probability
equals
\[
      (r-k)\sum_{p\le\tau}\log p + O(\log\log(3\tau)),
\]
since the number of lifts is $p^{r-k}$, except in the
units model with $k=0$ where it is $\phi(p^r)$.
By the prime number theorem the difference from
$(r-k)\tau$ is at most $\epsilon\tau+C_\epsilon$ in
absolute value for every fixed $\epsilon>0$. Taking
expectations shows that \eqref{eq:costnats} implies
$\E\tau/B_H\le b+o(1)$ and permits any strict slack in
the corresponding mean constraint for large $H$.

\subsect{Attainment}
For one fixed positive normalized cutoff use the last prime
up to that multiple of $B_H$. Its cost ratio tends to the
specified value by the prime number theorem. For a mixture
of two cutoffs with normalized mean strictly below $b$,
first observe up to a prime tending to infinity and of
order $o(B_H)$. Its phase provides a choice with probability
converging to any desired weight, even conditionally on
$\G_k$, since the number of equiprobable lifts diverges.
If one normalized cutoff is zero use this first observation
itself for that option. The uniform conditional approximation
gives the required mixture of success probabilities, without
any independence assumption on the choice. Each value
of the majorant below is a function value or a chord between
two such values. We can remove the slack by continuity
and a diagonal choice. This proves both attainments.

\subsect{Powers at least three}
Put $a=1/q$. The maximum of $\lambda^a p_m(\lambda)$ is
$R_m(a)=(m+a)^{m+a}e^{-(m+a)}/m!$. For $a\le1/2$,
\[
    \log\frac{R_{m+1}(a)}{R_m(a)}
       =\int_0^1\log(m+a+t)\dd t-\log(m+1)<0
\]
by strict concavity of the logarithm. Thus $f(b)/b$ is
largest on branch zero at $b_*$, uniquely. To its right
this branch is strictly concave by differentiation. Its
tangent at $b_*$ runs through the origin. This proves the
first formula by concavity and the chord bound.

\subsect{Every squarefree branch has a point of strict contact}
Now $q=1$. With $\lambda=1/b$ the derivative of branch $m$
in $b$ is $\lambda(\lambda-m)p_m(\lambda)$. Its derivative
in $\lambda$ is
$p_m(\lambda)(2\lambda-m-(\lambda-m)^2)$, positive in
the interior of the branch. Thus each branch is strictly
concave and the slope jumps upwards at every junction.

Take $x=m+1/2$. We claim that the tangent
$p_m(x)(1+xb)/2$ at $b=1/x$ lies strictly above every
other point of the graph. Write $R_m=R_m(1/2)=\sqrt x p_m(x)$.
On any branch $n\ge m$ use
$\sqrt\lambda p_n(\lambda)\le R_n\le R_m$ and the
arithmetic-geometric mean inequality, with equality
possible only at the stated point.

For $n<m$ write $y=n+1/2$ and $d=x-y\ge1$.
Expand the logarithmic integral above about each integer
$l=n+1,\ldots,m$. Then
\[
 \log\frac{R_n}{R_m}
  =\sum_{l=n+1}^m\sum_{j\ge1}\frac{(2l)^{-2j}}{2j(2j+1)}
  \le\sum_{l=n+1}^m\frac1{24(l^2-1/4)}
  =\frac{d}{24xy}.
\]
For positive $\lambda\in[n,n+1]$,
\begin{align*}
 \log\frac{R_n}{\sqrt\lambda p_n(\lambda)}
        +\log\frac{x+\lambda}{2\sqrt{x\lambda}}
 &\ge \frac{(\lambda-y)^2}{2(y+1/2)}
        +\frac{(x-\lambda)^2}{2(x+y+1/2)^2}\\
 &\ge \frac{d^2}{2(y+1/2+(x+y+1/2)^2)}
    >\frac d{24xy}.
\end{align*}
For the first term integrate $(t-y)/t$ from $y$ to $\lambda$.
For the second use $-\log(1-z)\ge z$ at
$z=(x-\lambda)^2/(x+\lambda)^2$. The next line uses
Cauchy--Schwarz and
$12dxy>y+1/2+(x+y+1/2)^2$. For this last inequality substitute
$x=y+d$ and expand the difference in $y-1/2,d-1$. Its
constant term is $7/4$ and all coefficients are nonnegative.
Combining the displays proves strict contact.

\subsect{Joining the branches}
Between two successive strict contact points, split the
interval at the junction. For a slope $s$ between the two
contact slopes compare the maxima of $f(b)-sb$ on the
two closed pieces. The left maximum less the right one
has opposite signs at the two contact slopes. It increases
strictly with $s$. Indeed the left maximizer lies strictly
to the left of the junction since the left slope there is
zero, and the right maximizer lies at or to its right.
Comparing the maxima at two slopes gives strict increase.
At the unique zero of the difference neither maximizer can
be the junction, by uniqueness of the left maximum.
Both are interior since the slope lies strictly between
the contact slopes. The line joining them is therefore
tangent to both branches. Leave the graph unchanged outside
these segments. The slopes now decrease, and at the origin
the segments tend to zero. This gives a concave function,
minimal by the chord bound. Each strict contact point has
a neighborhood untouched by the segments.

\subsect{A numerical interval with rational bounds}
For \eqref{eq:numeric} only the interval $[2/3,2]$ between
the strict contact points on branches 1 and 0 matters.
Use $\lambda_0=0.6365872$, $\lambda_1=1.4369448$. At $b=1$
the chord joining $(1/\lambda_i,p_i(\lambda_i))$, $i=0,1$,
exceeds $0.4066921$. The tangents there have respective
intercepts and slopes given by
\[
   (i+1-\lambda_i)p_i(\lambda_i),\qquad
           \lambda_i(\lambda_i-i)p_i(\lambda_i).
\]
Both intercepts are below $0.19227992$ and both slopes
below $0.21441223$. Thus the line with these two upper
bounds majorizes both branches on the interval, hence
also their connecting chord. At one its value is
$0.40669215$. All decimal inequalities here follow by
bounding $e^{-t}$ between the Taylor polynomials at zero
through degrees 21 and 20 for $0\le t\le3/2$.
\end{proof}

\section{How predictions change during observation}\label{sec:sheet}

For a fixed fraction $s$ of the window the predictor changes
as we read more primes. Using the cutoff exponent $t$ as
time gives a simple law for this evolution. It also makes
the predictor appear to stop changing at $t=1/r$, when the
remaining error can still be large. To see these changes too,
we start observing at an arbitrary cutoff and measure time
by the fraction of the remaining variance that we explain.

\subsect{A first statement on the original scale}
Fix $T_0>0$. At position $s\in[0,1]$ and time $t\in[0,T_0]$
write
\begin{equation}\label{eq:original}
   M_r(s,t)=\frac{\widehat S_{r,H^t}(Hs)-\rho_r Hs}{\sigma_r}.
\end{equation}
Interpolate linearly in $s$ as before. In $t$ take the
values at zero, $T_0$ and the times when primes are read,
and interpolate linearly between them.

\begin{cor}\label{cor:sheet}
Under either law, for any $0\le k<r_0$, the fields
$M_r$ converge jointly in $C([0,1]\times[0,T_0])$ to independent
centered Gaussian fields with respective covariances
\begin{equation}\label{eq:sheet}
   v_r(\min(t,t'))\,\frac{s^{1/r}+(s')^{1/r}-|s-s'|^{1/r}}2 .
\end{equation}
The same holds with the predictions replaced by the
conditional means given $\D_{H^t}$.
\end{cor}

In the notation of \cite[(1.1)]{AWX} this is a fractional
Brownian sheet with indices $(1/(2r),1/2)$ at $(s,v_r(t))$.
The limit has independent increments as primes are read.
The variable $s$ instead measures partial counts with
dependent increments.

\subsect{Starting later}
Choose one level $r$ and a deterministic starting cutoff
$z=z_H\ge1$ such that
\[
    L_0=L_r(H,z)\to\infty,\qquad z/\xx\to a\in[0,\infty].
\]
The observation indices are $z$, successive primes $y>z$
and $\infty$. At the last index take the actual counts as
predictions. Define
\begin{align}
    u_y&=(1-H^{-1})(1-L_r(H,y)^2/L_0^2)+H^{-1}(1-z/y),
                                                \label{eq:uy}\\
    M_{r,z}(s,u_y)&=\frac{\widehat S_{r,y}(Hs)-
                         \widehat S_{r,z}(Hs)}{L_0}. \label{eq:finem}
\end{align}
The term of size $O(H^{-1})$ separates ties. Interpolate
linearly between successive times $u_y$. For any fixed
$H$ the terminal value at one is the limit almost surely,
since the candidate set eventually stabilizes and $t_{r,y}\to1$.

Write $R_{r,c}$ for the covariance kernel of $G_{r,c}$.
For $0<a<\infty$ define $a(u)$ by
\[
            J_r(a(u),1)=(1-u)J_r(a,1)\qquad(0\le u<1).
\]
This is well defined by \eqref{eq:Kfacts}, since the
integral decreases continuously from infinity to zero.
When $a$ is zero or infinity use $a(u)=a$. Set
\[
      Q_{r,a}(u)=(1-u)R_{r,a(u)}\quad (u<1),\qquad
      Q_{r,a}(1)=0.
\]

\begin{thm}\label{th:sheet}
Under either law the field \eqref{eq:finem} converges in
$C([0,1]^2)$ to a centered Gaussian field with covariance at
$(s,v)$ and $(s',v')$ equal to
\begin{equation}\label{eq:finesheet}
         R_{r,a}(s,s')-Q_{r,a}(\min(v,v'))(s,s').
\end{equation}
The assertion holds jointly with independent limits for a
fixed finite list of such choices, provided that for any two
at the same level the smaller starting standard deviation
divided by the larger tends to zero. In these results one
can replace both predictions by conditional means given the
corresponding fields \eqref{eq:data}.
\end{thm}

For the whole count $s=1$ the limiting motion is always
standard Brownian motion. In the spatial variable, at
$a=0$ we recover a fractional Brownian sheet, at $a=\infty$
an ordinary Brownian sheet. At a finite positive $a$, the
covariance of the remaining error changes shape as well as
size. For example, \eqref{eq:crossover} gives the relative
sizes of the linear and quadratic terms as we pass $\xx$.
At the same level we may observe all three limits jointly
by starting at $1$, at $\xx$, and at any later scale
$z/\xx\to\infty$ with $D_r\to\infty$ at $z$.

\begin{proof}
We work first at the observation indices. The largest time
step in \eqref{eq:uy} tends to zero. For $z\le\sqrt{\xx}$,
$L_0^2\asymp\xx$, and the explained variance divided by
$\sigma_r^2$ is uniformly within $o(1)$ of a continuous
function of the real cutoff by Lemma~\ref{lem:smooth}.
Its jumps are therefore $o(1)$. For $\sqrt{\xx}<z\le\xx$,
the jump in explained variance at $p$ is at most $E_p(H)$
from Section~\ref{sec:variance}, since each newly included
support contains $p$. Use $E_p(H)\ll\xx/p$ and
$L_0^2\gg\xx/\log\xx$. For $z\ge\xx$ use $E_p(H)\ll H/p^r$
and $L_0^2\asymp H z^{1-r}/\log z$. This proves the claim.

\subsect{The residual kernels}
Take indices with $u_y\to u<1$. Then
$L_r(H,y)^2\sim (1-u)L_0^2$ diverges and $y/\xx\to a(u)$.
Indeed for $a=0$ we have $L_0^2/(\xx/\log\xx)\to\infty$
by Theorem~\ref{th:scale}, so $y/\xx$ must still tend to
zero. For finite positive $a$ use the third and fourth
lines of the same theorem and strict decrease of $J_r$.
At infinity the assertion is immediate. By
Theorem~\ref{th:joint}, part 1, the conditional residual
$(S_r-\widehat S_{r,y})/L_0$ on the window has a centered
Gaussian limit with kernel $Q_{r,a}(u)$. At $u=1$ the
residual tends to zero. If its own scale diverges, this
follows by rescaling. If bounded, use the moment bounds
for deletions at Poisson levels and the bounded difference
between predictor and candidate count. These arguments apply
by subsequences and include all fixed moments of the norms
under the conditional laws.

Write $Y=M_{r,z}(\cdot,1)$ for the terminal path and
$P(y)=\E(Y\mid\D_y)$ for its martingale. The difference
between $P(y)$ and $M_{r,z}(\cdot,u_y)$ is the conditional
mean of the last residual. Its norm tends to zero almost
surely uniformly over $y$. Indeed on every subsequence as
above, weak convergence and uniform integrability give
convergence of the means at each fixed position, and the
bounds on expected moduli give equicontinuity. In particular
$P(z)\to0$, so subtracting it for the version with both
conditional means makes no difference to the limit.

\subsect{Merging the observations}
Fix finitely many positions and indices for each field,
with convergent times, and include all starting indices.
Sort these cutoffs together. On a subsequence their order
is fixed and every active field has a limiting time at each
cutoff after it starts. On each successive interval $[b,c]$
take the vector of fields active from $b$, using just the
selected spatial positions. For these fields continue to
write $Y,P$ for the terminal and martingale vectors.
At either endpoint $y$ we have for every fixed vector $h$
\begin{equation}\label{eq:invertcf}
 \E(e^{ih\cdot Y}\mid\D_y)=
         e^{ih\cdot P(y)}e^{-h^\top Q(y)h/2}+o_{L^1}(1),
\end{equation}
where $Q(y)$ is block diagonal, with the blocks just
computed at the limiting times there. Indeed the convergence
of residuals is joint with independent limits across
levels by Theorem~\ref{th:joint}. At the same level the
residual numerators agree, and among the active components
only the one with smallest $L_0$ can have a nonzero limiting
residual, by separation of the scales. Boundedness permits
passage to $L^1$.

Condition \eqref{eq:invertcf} at $c$ again on $\D_b$ and
compare with the identity at $b$. The deterministic Gaussian
factor is positive even for a singular covariance. Dividing
by it and by the phase at $b$ gives
\[
 \E\left(e^{ih\cdot(P(c)-P(b))}\mid\D_b\right)
    =e^{-h^\top(Q(b)-Q(c))h/2}+o_{L^1}(1).
\]
Iterating from the last interval proves convergence to
independent Gaussian increments with the displayed covariance
differences. The intermediate matrices telescope for each
field. Thus the finite-dimensional limits have covariance
\eqref{eq:finesheet} and do not depend on the extractions.

\subsect{Tightness}
The terminal paths $Y$ are tight in the unconditional laws
by integration of the bounded continuous tests in
Theorem~\ref{th:joint}. Their norms have bounded moments of
every fixed order, also unconditionally. For $z\le A\xx$
the proof of Corollary~\ref{cor:paths} bounds the expectation
of the dyadic sum $A_T(z)$ of arbitrarily high order.
The rescaling from $T$ to $H$ costs a bounded factor by
\eqref{eq:control}. For $z/\xx\to\infty$ use the uniform
moment bounds on good data from Proposition~\ref{prop:late}
and the failure probabilities in Lemma~\ref{lem:rates},
taking $B$ large compared to the order of the moment.

For a finite vector of positions Jensen's inequality gives the
same moment bounds for $P(y)$. Partition $[0,1]$ into $m$
equal intervals. Use as indices $y_i$ the last observations
up to $i/m$, including $\infty$ at the end. The corresponding
times tend to $i/m$ by the mesh bound. Doob's inequality
gives
\[
 \pr\left(\max_i\sup_{y_{i-1}\le y\le y_i}
         |P(y)-P(y_{i-1})|>\eps\right)
     \ll\eps^{-4}\sum_i\E|P(y_i)-P(y_{i-1})|^4 .
\]
This includes the terminal index by martingale convergence.
At fixed $m$ the fourth moments converge. Their limiting
sum is at most three times the sum of the squared traces of
the increment covariances, by the Gaussian fourth moment
formula. It tends to zero as $m$ increases, since the traces
of the residual covariances are continuous and decreasing.
This also controls the largest jump.

For the spatial modulus, $\omega(P(y),\delta)$ is bounded
by the conditional expectation of $\omega(Y,\delta)$ given
$\D_y$. The weak maximal inequality bounds the probability
of exceeding $\eps$ anywhere in $y$ by
$\eps^{-1}\E\omega(Y,\delta)$. Its limsup tends to zero
with $\delta$ by tightness and uniform integrability.
Take a fine fixed spatial grid, then use the time estimate
on its values. This proves joint control of the moduli in
probability. The interpolation changes the step functions
by at most the largest jump, which vanishes in probability
in uniform norm. This finishes the proof.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sheet}]
Take $z=1$. Then $L_0\sim\sigma_r$ and the observation
time at $H^t$ (using the last prime read, or one) is
$v_r(t)+o(1)$ uniformly in $t$ by Lemma~\ref{lem:smooth}.
Use the continuous limiting time change in
Theorem~\ref{th:sheet} and the vanishing interpolation error.
\end{proof}

\section{Finite samples of starting points}\label{sec:transfer}

For integers $X\to\infty$ take $a$ uniform in $[1,X]$ or
$(X,2X]$, or take $a$ uniform among primes in $(X,2X]$.
Put $A_p=-a\bmod p^R$. In this section $k=0$, so the data
at $y$ consist precisely of $a$ modulo
\[
                   Q_y=\prod_{p\le y}p^R.
\]
Denote the sample law by $\pr_X$ and the corresponding
product law by $\pr$ (units for prime starts). Let $\mathcal C$
denote the vector of all sets $\scr_r\cap(0,H]$, $r\in\R$.

For the prime sample we use the following input, with a
fixed $A$ and uniformly for $q\le X^{1/4}$, $(a_0,q)=1$,
\begin{equation}\label{eq:AP}
 \pr_X(a\equiv a_0\bmod q)
             =\phi(q)^{-1}+O(X^{-1/2}(\log X)^A).
\end{equation}
Dirichlet GRH suffices, with $A=2$. Apply
\cite[Corollary~2]{EP} at both endpoints for $q\ge3$,
and also at modulus three for the normalizing count.
The cases $q=1,2$ are immediate. For the GRH input see
the work of Alp\"oge with Claude \cite{Alpoge} and the
Dirichlet case of OpenAI \cite[Corollary~1.2]{OAI}.
We keep \eqref{eq:AP} explicit in the prime sample result.
It is used only in this section.

\begin{thm}\label{th:transfer}
For the prime sample assume \eqref{eq:AP}. There exist
$c_0,c_1,c_2>0$ such that for
\[
    H\to\infty,\qquad H\le c_0(\log X)^{r_0},
                       \qquad 1\le y\le c_1\log X ,
\]
the laws of $(\mathcal C,(A_p)_{p\le y})$ have total variation
distance at most $O(\epsilon_X)$, with
\[
                    \epsilon_X=\exp(-c_2\log X/\log H).
\]
The same bound holds for the two conditional laws of
$\mathcal C$ at \emph{every} common admissible value of the
data, meaning any class for integer starts and any unit class
for prime starts.

For observations in this range the conditional conclusions of
Theorem~\ref{th:joint} hold in probability over the sampled
data. The entropy formulas in Theorem~\ref{th:entropy}
hold for the samples, including the stopped formulas for
rules restricted to this range.
\end{thm}

The transfer includes cutoffs on the last deletion scale
if $H$ grows sufficiently slowly. It does not allow reading
residues at every prime, which would identify a finite starting
integer. The comparison includes the entire joint pattern and
the observed residues. The budget optimization in
Section~\ref{sec:decision} is stated only in the product
models.

\begin{proof}
We adapt the stopped expansion of \cite[Section~10]{Local}
to several depths and to a prescribed initial class.
Write $Q=Q_y$, $Y=X^{r_0/(10R)}$ and choose $c_1$ so small
that $Q\le X^{1/(50R)}$, using the prime counting bound.
For every $d$ coprime to $Q$ with $Qd\le X^{1/4}$, the
conditional probability of any admissible class modulo $d$
differs from the corresponding product probability by
\begin{equation}\label{eq:countcost}
           O(E_X),\qquad E_X=QX^{-1/2}(\log X)^{A+2},
\end{equation}
taking $A\ge0$. Indeed, the Chinese remainder theorem gives
a single class modulo $Qd$. Divide the estimate for it by
the estimate for the initial class, of probability at least
$1/(2Q)$ in the sample. Use \eqref{eq:AP} for primes and
the elementary $O(1/X)$ error for integers. This also shows
that every initial class under consideration occurs.

Fix this initial class. Ignore $p^{r_0}>Y$. The conditional
cost in total variation under either law is
\[
     \ll QH\log X\sum_{p^{r_0}>Y}p^{-r_0}
                \ll QH\log X\,Y^{1/r_0-1}.
\]
Indeed a hit at any level requires a hit modulo $p^{r_0}$.
In the sample count all positive multiples up to $3X$
and use the lower bound for the initial class probability.
In the product law the conditioned tail is unchanged.
The chosen exponents save a fixed power of $X$.

Start with the sets surviving the initial class, and
apply the remaining primes up to $p^{r_0}\le Y$ in order.
For fixed phases let $U_p$ delete, in each component, the
sites in the corresponding forbidden class. As a pushforward
on signed measures on the finite set of patterns, $U_p$
has norm at most one in the sum of absolute masses.
Expand $U_p=I+(U_p-I)$, stopping a branch of this expansion
as soon as the set $T$ of selected differences satisfies
\[
            D=\prod_{p\in T}p^{r_0}>Y.
\]
Leave all subsequent operators unexpanded on such a branch.
Each resulting branch is determined by $T$, and $D\le Y^2$.
The true modulus is $d=D^{R/r_0}$, with $Qd\le X^{1/4}$.

A difference vanishes if the prime misses all the original
sites modulo $p^{r_0}$. Thus there are at most
$H^{|T|}D^{R/r_0-1}$ choices of phases for $T$ to consider.
Each contributes norm at most $2^{|T|}$ before probability
weighting. On branches expanded to the end with $D\le Y$
the term depends only on these phases, so \eqref{eq:countcost}
bounds the comparison for each choice. For stopped branches,
future deletions can depend on the selected phases. Bound
each expectation separately by the norm bound times the
probability of this choice. The sum of its two probabilities
is at most $2\cdot 2^{|T|}/d+O(E_X)$ since $p/(p-1)\le2$.
Nonunit choices at primes in the expansion are impossible
for prime starts under both laws.

With $\gamma=1-1/\log H$, the total cost besides the tail
is therefore at most a constant times
\begin{equation}\label{eq:branch}
  \left(Y^{\gamma-1}
        + E_X Y^{2(\gamma+R/r_0-1)}\right)
                  \prod_p(1+4H/p^{r_0\gamma}).
\end{equation}
Here we used $D^{-1}\le Y^{\gamma-1}D^{-\gamma}$ on
stopped branches and $D\le Y^2$ on every branch.
The log of the product is $O(H^{1/r_0}/\log H)$.
For $p^{r_0}\le H$ sum $O(1+\log(H/p^{r_0}))$ by partial
summation and the prime counting bound. For larger powers
sum $O(H/p^{r_0\gamma})$ by dyadic intervals, using
$\gamma-1/r_0$ bounded below. The second term in parentheses
saves a fixed power of $X$ by \eqref{eq:countcost}, and the
first equals $\exp(-r_0\log X/(10R\log H))$. Choosing $c_0$
small enough gives the conditional bound. The two laws of
the initial class differ by $O(E_X)$ in total variation
by summation over at most $Q$ classes before conditioning.
This proves the joint bound too.

\subsect{Consequences for conditioning}
The error is smaller than any fixed negative power of $H$.
The local limits involve fixed differences and polynomial
multipliers. The path and point process moments grow at
most polynomially for fixed orders in the stated regimes.
The predicted counts and candidates are determined by the
initial class. For the bridges the conditioning probability
is bounded below by an inverse power of $H$ on data where
the scaled mass stays bounded away from zero, which has
probability tending to one under the prescribed central
conditions. More precisely, one may take data-measurable
targets for which the normalized Gaussian offsets converge
in probability to fixed vectors and the integer deletion
requirements equal fixed admissible values with probability
tending to one. In the product model extract almost sure
convergence from any subsequence, then apply part 3 of
Theorem~\ref{th:joint}. Thus the conditional comparisons suffice even
after the further conditioning. The chance of exceptional
data is transferred by the marginal bound, using the whole
transcript up to the largest allowed cutoff if needed.
This gives convergence in probability in the finite sample.

Finally processing the observations by any fixed stopping
rule, retaining or rounding predictions, and computing the
counts can only decrease the joint total variation distance.
For two joint laws of $(N,Z)$ at distance $\delta$, with $Z$
any such data, the conditional entropies differ by at most
\[
             h_2(\delta)+\delta\sum_r d_r\log(H+1)
\]
where $h_2$ is binary entropy in nats. Split each law into
the common part of mass $1-\delta$ and its remainder. Revealing
this split changes conditional entropy by at most
$h_2(\delta)$, and on the remainder use the size of the
alphabet of $N$. This proves the entropy assertions, since
$F_r=O(\log H)$ uniformly by \eqref{eq:uniformF}.
\end{proof}

\subsect{Assistance}
OpenAI Codex (GPT-6) provided substantial assistance with
research, proofs, literature searches, writing, internal review
and preparation of files. No part is claimed to have been
verified and understood by a human.


\begin{thebibliography}{99}
\fontsize{9.5pt}{11.35pt}\selectfont\raggedright
\interlinepenalty=10000
\setlength{\itemsep}{3pt}
\setlength{\parskip}{0pt}

\bibitem{Alpoge}
L.~Alp\"oge, \emph{[Announcement of work with Claude on the Riemann hypothesis and the generalized Riemann hypothesis]}, \href{https://alpo.ge/remark.pdf}{November 2026}. See also the \href{https://github.com/lsernau/grh-lean/tree/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact}{compact Lean version by lsernau and collaborators with Claude, revision \texttt{72fead102f66}}.

\bibitem{AWX}
A.~Ayache, D.~Wu and Y.~Xiao, Joint continuity of the local
times of fractional Brownian sheets,
\emph{Ann. Inst. Henri Poincar\'e Probab. Stat.} \textbf{44}
(2008), 727--748. \doi{10.1214/07-AIHP131}.
\href{https://www.numdam.org/item/AIHPB_2008__44_4_727_0.pdf}{Full text}.

\bibitem{CT}
T.~M.~Cover and J.~A.~Thomas, \emph{Elements of Information Theory},
2nd ed., Wiley, 2006. \doi{10.1002/047174882X}.

\bibitem{ELR}
E.~H.~El Abdalaoui, M.~Lema\'nczyk and T.~de la Rue,
A dynamical point of view on the set of $\mathcal B$-free integers,
\emph{Int. Math. Res. Not. IMRN} \textbf{2015}, 7258--7286.
\doi{10.1093/imrn/rnu164}. Cited version \arp{1311.3752v3}.

\bibitem{EP}
A.-M.~Ernvall-Hyt\"onen and N.~Paloj\"arvi, Explicit bound for
the number of primes in arithmetic progressions assuming the
Generalized Riemann Hypothesis, \emph{Math. Comp.} \textbf{91}
(2022), 1317--1365. \doi{10.1090/mcom/3691}.
Cited version \arp{2003.01925v4}.

\bibitem{Gor}
O.~Gorodetsky, Smooth numbers and the Dickman $\rho$ function,
\emph{J. Anal. Math.} \textbf{151} (2023), 139--169.
\doi{10.1007/s11854-023-0328-6}. Cited version \arp{2211.08973v6}.

\bibitem{GMR}
O.~Gorodetsky, A.~P.~Mangerel and B.~Rodgers,
Squarefrees are Gaussian in short intervals,
\emph{J. Reine Angew. Math.} \textbf{795} (2023), 1--44.
\doi{10.1515/crelle-2022-0066}. Cited version \arp{2112.12234v3}.

\bibitem{G}
G.~Grimmett, Statistics of sieves and square-free numbers,
\emph{J. London Math. Soc.} (2) \textbf{43} (1991), 1--11.
\doi{10.1112/jlms/s2-43.1.1}.
\href{https://www.statslab.cam.ac.uk/~grg1000/papers/jlms43-1.pdf}{Author's copy}.

\bibitem{GH}
G.~R.~Grimmett and R.~R.~Hall, The asymptotics of random
sieves, \emph{Mathematika} \textbf{38} (1991), 285--302.
\doi{10.1112/S0025579300006628}.
\href{https://www.statslab.cam.ac.uk/~grg1000/papers/math38-285.pdf}{Author's copy}.

\bibitem{Hall}
R.~R.~Hall, Squarefree numbers on short intervals,
\emph{Mathematika} \textbf{29} (1982), 7--17.
\doi{10.1112/S0025579300012110}.

\bibitem{KP}
G.~Keraitis, Independent fractional Brownian limits for
power-free counts at prime centres, Zenodo, version 2.0,
30 November 2026. \doi{10.5281/zenodo.24694452}.

\bibitem{KE}
G.~Keraitis, Spectral Erd\H{o}s--Kac law and noise sensitivity
of arithmetic sieves, Zenodo, A4, 2 December 2026.
\doi{10.5281/zenodo.24760593}.

\bibitem{KT}
G.~Keraitis, Coarse-mode thinning and additive correlations
in power-free sieves, Zenodo, A3.5.2, 3 December 2026.
\doi{10.5281/zenodo.24778953}.

\bibitem{KH}
G.~Keraitis, Arithmetic hyperuniformity under local
perturbations and phase diffusion: coincidence rigidity and
crossover laws, Zenodo, version 5.3.1, 11 December 2026.
\doi{10.5281/zenodo.25104800}.

\bibitem{KA}
G.~Keraitis, Sharp compensation depth for power-free
integers: adaptive anti-concentration and additive tightness,
Zenodo, version 1.0.1, 11 December 2026.
\doi{10.5281/zenodo.25106094}.

\bibitem{KD}
G.~Keraitis, Adaptive geometry in dynamically perturbed
arithmetic fields: critical noise, observable information loss
and sharp compensation depth, Zenodo, version 1.0.1,
12 December 2026. \doi{10.5281/zenodo.25119794}.

\bibitem{Mir}
L.~Mirsky, Arithmetical pattern problems relating to divisibility
by $r$th powers, \emph{Proc. London Math. Soc.} (2) \textbf{50} (1949),
497--508. \doi{10.1112/plms/s2-50.7.497}.

\bibitem{MV}
H.~L.~Montgomery and R.~C.~Vaughan, The large sieve,
\emph{Mathematika} \textbf{20} (1973), 119--134.
\doi{10.1112/S0025579300004708}.

\bibitem{OAI}
OpenAI, \emph{The extended Riemann hypothesis for Dedekind zeta functions}, \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026/paper.pdf}{preprint of 11 December 2026}, OpenAI Math, revision \texttt{0a7d702ba75d}.

\bibitem{Local}
B.~Pouly, A local limit theorem for power-free integers
in short intervals, Zenodo (2026). \doi{10.5281/zenodo.25252329}.

\bibitem{Vas}
S.~Vaseghi, A sharp refresh scale for power-free interval counts,
Zenodo, version 1.0, 8 November 2026.
\doi{10.5281/zenodo.24050883}.

\end{thebibliography}
\end{document}